\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,xcolor}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!45!black,pdftitle={Realizability of configuration probabilities by measurable sets in the plane},
 pdfauthor={Daniel Varga}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\Tw}{\mathbb T_\omega}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cR}{\mathcal R}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}
\newcommand{\cTbar}{\overline{\mathcal T}}
\newcommand{\Ttri}{\mathcal T_{\triangle}}
\newcommand{\agf}{\alpha_{\mathrm{gf}}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\st}{\preceq_{\mathrm{st}}}
\newcommand{\HN}{\textsf{OpenAI-dependent}}
\newcommand{\CL}{\textsf{Classical}}
\newcommand{\pind}{p^{\mathrm{ind}}}
\DeclareMathOperator{\TV}{TV}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\COR}{COR}
\title{Realizability of configuration probabilities\\ by measurable sets in the plane}
\author{D\'aniel Varga\thanks{Supported by grant NKFIH-153165 and by the Ministry of
Innovation and Technology \mbox{NRDI Office} within the framework of the
Artificial Intelligence National Laboratory \mbox{(RRF-2.3.1-21-2022-00004)}.}\\[3pt]
{\small Alfr\'ed R\'enyi Institute of Mathematics, Budapest}\\
{\small\href{mailto:daniel@renyi.hu}{daniel@renyi.hu}}}
\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
A periodic measurable set $A$ in the plane determines, for every finite
point set $X$, the probability $p_A(X)$ that a randomly placed copy of
$X$ lies in $A$. Given instead numbers $p(X)$ that are consistent as
probabilities, invariant under rigid motions, and zero on prescribed
forbidden configurations, such as pairs of points at distance one, is
there a set avoiding these configurations that produces them? Using an
OpenAI theorem on radial positive-definite functions, we show that
every such system can be enlarged, by adding points in a smallest
possible way, to one produced by a random measurable set. If the
forbidden configurations are pairs of points, the enlarged system still
vanishes on them; hence a system giving a single point the largest
possible probability always comes from a random measurable set avoiding
the forbidden pairs. For unit equilateral triangles this fails, and we
give an explicit example. For every family of forbidden configurations,
the linear programming bounds obtained from finite point sets converge
to this largest probability.
\end{abstract}

\section{Introduction}

Fix a family $\cT$ of finite subsets of the plane, each with at least
two points, such that every rigid motion maps members of $\cT$ to
members of $\cT$. We call the members \emph{forbidden configurations},
and we say that a set \emph{avoids} $\cT$ if it contains no member of
$\cT$. Three examples guide the paper.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Unit pairs.} The family $\cT_1$ consists of all pairs of
points at distance one. A set avoids $\cT_1$ if it contains no two
points at distance one.
\item \emph{Distance sets.} For a set $D\subset(0,\infty)$, the family
$\cT_D$ consists of all pairs of points whose distance belongs to $D$.
\item \emph{Unit triangles.} The family $\Ttri$ consists of the
vertex sets of all equilateral triangles of side one.
\end{itemize}

Suppose that a measurable periodic set $A\subset\R^2$ avoids $\cT$.
Place a finite configuration $X$ at random: choose its orientation
uniformly, and its position uniformly over one period cell of $A$. Let
$p_A(X)$ be the probability that every point of $X$ lands in $A$. For a
single point, this is the density of $A$. For a member of $\cT$, it is
zero.

We ask the reverse question. If someone gives us such probabilities
$p(X)$ for every finite configuration $X$, can we find a set that
produces them?

Here the input must satisfy all the usual rules of probability. For
example, the probability that two points both belong to the set cannot
exceed the probability that either specified point belongs to it. More
generally, the distribution of inside/outside patterns on a larger
configuration must restrict to the prescribed distribution on every
smaller one. We also require invariance under rigid motions. We call
such a consistent collection $p$ a \emph{law}, and we say that it
\emph{vanishes on $\cT$} if $p(T)=0$ for every $T\in\cT$. Although
$p(X)$ records only the event that all points of $X$ are inside, these
numbers determine every inside/outside pattern by inclusion--exclusion.

There are two different kinds of exact answer to our question. We may
seek one periodic set $A$ whose random placements give $p_A=p$.
Alternatively, we may allow a random measurable set $B$, requiring
\[
 \Prob(X\subset B)=p(X)\qquad\text{for every finite }X.
\]
The second possibility is more general: we may, for example, toss a coin
to choose between two different periodic sets before placing the chosen
set at random. A third, weaker goal is to match any prescribed finite
list of probabilities to arbitrary accuracy.

\subsection{Three densities}

Write $d=p(\{0\})$ for the probability that a single point is inside.
For a law coming from a periodic set, $d$ is its density. We compare
three numbers attached to a family $\cT$.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item $m(\cT)$ is the supremum of $d$ over the laws vanishing on $\cT$
that are produced by random measurable sets. When the members of $\cT$
have bounded diameter, it is the supremum of the densities of periodic
measurable sets avoiding $\cT$, and also the supremum of the upper
densities of all measurable sets avoiding $\cT$
(Lemma~\ref{lem:m-bounded}). For unit pairs this is the constant
usually denoted $m_1$.
\item $a(\cT)$ is the largest value of $d$ among all laws vanishing on
$\cT$.
\item $\alpha_0(\cT)$ is the infimum, over finite point sets $P$, of the
largest fraction of the points of $P$ that can be selected without
selecting a member of $\cT$. For unit pairs it is the infimum of the
independence ratios of finite unit-distance graphs.
\end{itemize}
Always $m(\cT)\le a(\cT)\le\alpha_0(\cT)$. Upper bounds for $m(\cT)$
are commonly proved on finite configurations. In the geometric
fractional chromatic number (GFCN) method, introduced in \cite{ACMVZ},
one maximizes the common single-point probability of a random subset of
a finite configuration $P$, subject to avoidance of $\cT$ and to
equality of the probabilities of congruent subsets; see also
\cite{MRVZ,DV}. Czifra, D\'ucz, Madarasi, Varga and Zs\'amboki
formulate the method for general forbidden families and ask for which
families these GFCN bounds converge to the measurable density
\cite[Section~7]{CDMVZ}. In the notation above, the GFCN bounds always
converge to $a(\cT)$ (Theorem~\ref{thm:finite-programs}), so their
question asks when $a(\cT)=m(\cT)$.

\subsection{Main conclusions}

The results using the OpenAI theorem on radial positive-definite
functions are marked \HN. The label \CL\ means that this input is not
needed.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,itemsep=6pt]
\item \textbf{Two-point probabilities decide exact measurable
realization, and probability zero means avoidance.} \CL.
A law is produced by a random measurable set exactly when
\[
 p(\{0,x\})\longrightarrow d\qquad\text{as }x\to0.
\]
Indeed, the probability that exactly one of $0,x$ is inside is
$2\bigl(d-p(\{0,x\})\bigr)$, and the condition says that this
probability tends to zero (Theorem~\ref{thm:criterion}). The condition
can fail: start with a randomly placed periodic set of positive density
and, on each finite configuration, independently retain occupied points
with probability $1/2$ (Example~\ref{ex:thinning}). For an invariant
random measurable set $B$ and a finite configuration $T$, the probability
$p_B(T)$ is zero exactly when the set of Lebesgue density points of $B$
almost surely contains no congruent copy of $T$. The same then holds for
every limit of such configurations, so passing from $\cT$ to its closure
costs nothing (Proposition~\ref{prop:avoidance}).

\item \textbf{Every law has a smallest measurable replacement that
only adds occupied points.} \HN.
This statement involves no forbidden family. For each fixed finite
configuration, the original and replacement patterns can be sampled
together so that every point originally inside remains inside. Among
measurable laws with this property, our replacement is smallest in the
same comparison. We call it the \emph{measurable envelope} of $p$ and
denote it by $\cR(p)$. If $s$ is the single-point probability of
$\cR(p)$, passing to the envelope changes the probability of \emph{any
event about membership of $k$ specified points} by at most $k(s-d)$,
and the factor $k$ cannot be replaced by a smaller one
(Theorem~\ref{thm:envelope}, Proposition~\ref{prop:sharp-k}).

\item \textbf{Two-point probabilities of an arbitrary law.} \HN.
A second construction keeps the single-point probability and all
two-point probabilities of an arbitrary law: for every $\rho>0$ some
random measurable set has the same density and the same probabilities
$p(\{0,x\})$ for all $|x|\ge\rho$ (Theorem~\ref{thm:separated-proxy}).
Three-point probabilities can change. For every law, $p(\{0,x\})$
converges as $|x|\to\infty$, and the limit is at least $d^2$
(Proposition~\ref{prop:spectral}).

\item \textbf{The GFCN bounds converge to the largest density of a
law, for every family.} \CL. For every forbidden family $\cT$ in the
plane,
\[
 a(\cT)=\alpha_0(\cT)=\text{the limit of the GFCN bounds}
\]
(Theorem~\ref{thm:finite-programs}). A law is the same thing as a
choice of feasible solutions of the GFCN programs on all finite
configurations that agree on common subsets
(Section~\ref{sec:gfcn-method}). If a random set avoiding $\cT$,
measurable or not, invariant or not, contains every point of the plane
with probability at least $c$, then $c\le a(\cT)$
(Corollary~\ref{cor:covering}).

\item \textbf{Inheritance.} \HN.
The envelope $\cR(p)$ of a law vanishing on $\cT$ need not vanish on
$\cT$. It does exactly when some measurable law vanishing on $\cT$ lies
above $p$ in the comparison of (2); an equivalent condition is
$\E\prod_{x\in T}g_x=0$ for all $T\in\cT$, where $g_x$ is the limit of
averages of the membership indicators at points very close to $x$
(Theorem~\ref{thm:inheritance}). We call $\cT$ \emph{inherited} if this
holds for every law vanishing on $\cT$. \emph{Every family of pairs is
inherited}, in particular $\cT_D$ for every distance set $D$. For an
inherited family, $a(\cT)=m(\cT)$, every law of density $m(\cT)$
vanishing on $\cT$ is produced by a random measurable set avoiding
$\cT$, and a law with $d\ge m(\cT)-\varepsilon$ changes by at most
$k\varepsilon$ on $k$ points when it is replaced by its envelope
(Theorem~\ref{thm:optimal-stability}). We can also say exactly which
pairs $(d,C)$, a density together with a two-point function
$C(x)=p(\{0,x\})$, occur: those for which, on every finite
configuration, the matrix of one-point and two-point probabilities is a
convex combination of matrices $\one_I\one_I^{\mathsf T}$ of subsets $I$
avoiding $\cT$ (Theorem~\ref{thm:pair-data}).

\item \textbf{Unit triangles are not inherited.} \CL.
We construct a law $p_\triangle$ of density $\pi/(18\sqrt3)=0.1007\ldots$
that vanishes on all unit triangles and whose membership indicators at
any two distinct points are independent. Its envelope is the whole
plane, and no measurable law vanishing on unit triangles lies above it
(Proposition~\ref{prop:triangle-law}). The law $p_\triangle$ is
nevertheless a limit of laws of periodic sets avoiding unit triangles,
and it is the limit of the random placements of the open set
\[
 \bigl\{z\in\C:\ \dist\bigl(z^2/2,\ \Z[\omega]\bigr)<1/6\bigr\},
 \qquad\omega=e^{i\pi/3},
\]
which contains no unit triangle (Remark~\ref{rem:triangle-set}). So the
method that proves $a(\cT)=m(\cT)$ for pairs does not apply to unit
triangles, and the example does not decide whether
$a(\Ttri)=m(\Ttri)$. We leave this open.

\item \textbf{Periodic sets.} \CL.
When the members of $\cT$ have bounded diameter, every measurable law
vanishing on $\cT$ can be approximated, on finitely many configurations
and to any prescribed error, by one periodic set avoiding $\cT$
(Theorem~\ref{thm:periodic-patterns}). Exact realization by one
periodic set is more restrictive; we characterize it in
Proposition~\ref{prop:exact-periodic}.
\end{enumerate}

For unit pairs the statements in (5) say the following. No law
vanishing on unit pairs has $d>m_1$, every such law with $d=m_1$ is
realized exactly by a random measurable set avoiding distance one, and
the GFCN bounds converge to $m_1$. The last fact is not new:
it is equivalent to the theorem of \cite{Ducz,GalanFD,LiSu} that the
infimum of the independence ratios of finite unit-distance graphs is
$m_1$ (Remark~\ref{rem:gfcn-known}). For distance sets the equality
$\alpha_0(\cT_D)=m(\cT_D)$ is part of \cite[Theorem~1.1]{HNfinite}. What
the present paper adds for these families are the statements about
individual laws: the envelope and its order characterization, the
error bounds, measurability of every optimal law, and the description
of the two-point data.

\subsection{Relation to the transfer results}

The finite-probability viewpoint is central to geometric fractional
colouring; see \cite{ACMVZ,MRVZ,DV,CDMVZ}. Our question starts with
probabilities already specified consistently on \emph{all} finite
configurations, and asks what geometric object they describe.

OpenAI's earlier Hadwiger--Nelson work \cite{HNold} introduced a way of
passing from abstract colourings to measurable objects. D\'ucz
\cite{Ducz}, Gal\'an \cite{GalanFD} and Li--Su \cite{LiSu} used this
approach to identify the
extremal density obtained from finite independent-set problems with the
measurable independence density. The newer companion paper
\emph{Finite tests for Euclidean distance colorings} \cite{HNfinite}
provides a transfer theorem that applies on the entire real plane.
This allows us to treat an individual law and all its real test
configurations together.

The precise external input is \cite[Theorem~6.1]{HNfinite}, restated as
Theorem~\ref{thm:radial} below. It concerns two-point correlations;
its formulation and its role in the construction are explained in
Section~\ref{sec:envelope}. The results marked \HN\ use this input,
with the remaining arguments proved here. Some important ingredients
are already explicit in the companion paper. These include the
projection onto the continuous factor \cite[Lemma~7.2]{HNfinite}, the
step of keeping the points whose projected membership probability is
positive \cite[Lemma~8.4]{HNfinite} (attributed there to Gal\'an
\cite[proof of Theorem~13]{GalanFD}), measurability
at reward optima \cite[Corollary~8.5]{HNfinite} and sampling that
preserves pair probabilities \cite[proof of Lemma~12.3]{HNfinite}.
Those results are stated for planes over countable fields and for
forbidden distances. Our focus is the smallest measurable replacement
of a prescribed law on the whole real plane, its characterization by
an order, the error bounds it gives, the description of the two-point
data, the separation between what holds for every forbidden family and
what needs the family to be inherited, and the distinction between
exact and approximate realization.

The regular-cover theorem of \emph{The chromatic number of the
Euclidean plane is seven} \cite[Theorem~5.3]{HNseven} answers a
different question: it produces geometrically regular covers from
the existence of a colouring. It does not assert preservation of
prescribed probabilities $p(X)$. We explain this distinction in
Section~\ref{sec:scope}.

\subsection{Relation to decks and to the realizability problem}

For a subset $E$ of a group, the \emph{$k$-deck} of $E$ records, for
every set $T$ of at most $k$ points, the number of translates of $T$
contained in $E$ \cite{JK,KK,RSreals}; for finite subsets of the plane,
Pebody, Radcliffe and Scott \cite{PRS} count copies under rigid motions
instead. For a periodic measurable set $A$, the numbers $p_A(X)$ with
$|X|\le k$ are the normalized analogue of this $k$-deck, and
$x\mapsto p_A(\{0,x\})$ is the autocorrelation function of $A$ averaged
over rotations, the function constrained by the linear programming
bounds of \cite{ACMVZ,AM,KMOR}. The papers on decks ask whether the
$k$-deck determines the set: the $2$-deck does not, already in finite
cyclic groups \cite{KK}, and the $18$-deck determines a finite subset of
the plane up to a rigid motion \cite{PRS}. We ask instead which
consistent invariant systems of numbers are produced by sets. We prove
nothing about determination for a fixed $k$; for all $k$ together, a
measurable law determines the distribution of its random set modulo
null sets (Section~\ref{sec:exact-periodic}). For two-point
probabilities alone, our question is the \emph{realizability problem}
for random sets. McMillan \cite{McMillan} and Shepp \cite{Shepp}
answered it for $\pm1$-valued processes of mean zero on an arbitrary
index set by a condition on its finite subsets, with no regularity
required of the process; see \cite[Section~1]{LRM}.
Proposition~\ref{prop:pair-data-laws} is the statement of this kind for
laws vanishing on a forbidden family. Galerne and Lachi\`eze-Rey
\cite{GLR} characterize the two-point functions of translation-invariant
random measurable sets of finite specific perimeter by a positivity
condition and a Lipschitz condition at zero; random closed sets are
treated in \cite{LRM}. In Theorem~\ref{thm:pair-data} the random
measurable sets are invariant under rigid motions and avoid an inherited
forbidden family, and the condition at zero is continuity; without it,
by the OpenAI theorem, the prescribed two-point values are still
attained at all displacements of length at least $\rho$, for every
$\rho>0$.

\section{Laws and forbidden families}\label{sec:laws}

\subsection{Laws}

Fix $\cK=\mathrm{SO}(2)$ or $\cK=\mathrm O(2)$, and use the same choice
throughout. Let $\cG=\R^2\rtimes\cK$. Thus random placement includes
translations and rotations, and includes reflections when
$\cK=\mathrm O(2)$. All probes $X$ in this paper are finite subsets
of $\R^2$; arbitrary infinite containment events are not part of the
data.

A \emph{law} is a function
$p:\{X\subset\R^2:X\text{ finite}\}\to[0,1]$ satisfying
\begin{align}
 p(\varnothing)&=1, & p(gX)&=p(X)\quad(g\in\cG),\label{eq:axioms1}\\
 \pi_X^p(Y)&:=\sum_{Z\subseteq X\setminus Y}(-1)^{|Z|}p(Y\cup Z)\ge0
 &&(Y\subseteq X).\label{eq:mobius}
\end{align}
Here $\pi_X^p(Y)$ is the probability that precisely the points of $Y$ are
occupied on the probe $X$. For example, the probability that $x$ is
inside and $y$ is outside is $p(\{x\})-p(\{x,y\})$. The last axiom
requires all such pattern probabilities to be nonnegative. M\"obius
inversion recovers $p$ from them. The \emph{density} of $p$ is
$d=p(\{0\})$. Write $\cP$ for the class of all laws. A function
satisfying $p(\varnothing)=1$ and \eqref{eq:mobius}, but not
necessarily invariant under $\cG$, will be called a \emph{consistent
family}. We sometimes say \emph{abstract law} to stress that no set
producing $p$ is given.

We call a law $p$ \emph{measurable} if there is a random set $B$ with
jointly measurable membership map $(x,\omega)\mapsto\one_B(x,\omega)$
such that
\begin{equation}\label{eq:random-law}
 p(X)=p_B(X):=\Prob(X\subset B)
 \qquad\text{for every finite }X.
\end{equation}
Denote the class of measurable laws by $\cM\subset\cP$. A random set
$B$ with jointly measurable membership map for which $p_B$ is a law,
that is, for which $p_B$ is invariant under $\cG$, will be called an
\emph{invariant random measurable set}.

For a deterministic measurable set $A$ periodic under a full-rank lattice
$\Lambda$, let $D$ be a fundamental domain. Its random-placement law is
\begin{equation}\label{eq:pA}
 p_A(X)=\frac1{|D|}\int_D\int_{\cK}
       \prod_{x\in X}\one_A(t+Rx)\,dR\,dt,
\end{equation}
where $dR$ is normalized Haar measure. This expression does not depend on
the chosen fundamental domain or on the chosen period lattice of $A$.
It is a measurable law.

We now formalize the comparison used in the Introduction. A function of
a membership pattern is \emph{increasing} if adding occupied points can
never decrease its value. For $p,q\in\cP$, write $p\st q$ if, on every
finite probe, the expectation
of every increasing function of the occupation indicators under $p$ is at
most its expectation under $q$. This is \emph{finite-dimensional stochastic
order}. It implies $p(X)\le q(X)$ for every $X$, but the converse fails.
Equivalently, on each finite probe the two patterns can be sampled
together so that the pattern drawn from $p$ is contained in the one
drawn from $q$; Lemma~\ref{lem:coupling} proves this equivalence.
This distinction is essential to the least-majorant theorem below.
For finite probability vectors, our convention is
\[
 \TV(\pi,\pi')=\frac12\sum_Y|\pi(Y)-\pi'(Y)|.
\]

\subsection{Forbidden families}

A \emph{forbidden family} is a set $\cT$ of finite subsets of $\R^2$,
each with at least two points, such that $gT\in\cT$ for all $T\in\cT$
and $g\in\cG$. The empty family is allowed; it imposes no constraint. A
set $S\subseteq\R^2$ \emph{avoids} $\cT$ if no member of $\cT$ is a
subset of $S$. A law, or a consistent family, \emph{vanishes on $\cT$}
if $p(T)=0$ for every $T\in\cT$. Then $p(X)=0$ for every probe $X$
containing a member of $\cT$, and the pattern distribution $\pi_X^p$ is
carried by the subsets of $X$ that avoid $\cT$. Write
\[
 \cP(\cT)=\{p\in\cP:\ p\text{ vanishes on }\cT\},\qquad
 \cM(\cT)=\cM\cap\cP(\cT).
\]
The examples of the Introduction are the family $\cT_1$ of unit pairs,
the family $\cT_D$ of pairs at a distance in $D\subset(0,\infty)$, and
the family $\Ttri$ of unit triangles. A set avoiding $\cT_1$ is also
called \emph{$1$-avoiding}.

We call $\cT$ \emph{bounded} if $\sup_{T\in\cT}\diam T<\infty$; the
empty family is bounded. The
\emph{closure} $\cTbar$ of $\cT$ consists of the nonempty finite sets
$T'\subset\R^2$ of the following form: for some $k$ there are members
$T_n$ of $\cT$ with exactly $k$ points, enumerated as
$T_n=\{t^n_1,\ldots,t^n_k\}$, such that $t^n_i\to t_i$ for each $i$,
and $T'=\{t_1,\ldots,t_k\}$. Limit points may coincide, so $T'$ can have
fewer than $k$ points, and it can be a single point. The collection
$\cTbar$ contains $\cT$ and is invariant under $\cG$. When the number of
points of the members of $\cT$ is unbounded, applying the operation a
second time can produce further sets; we apply it once. For instance,
$\overline{\cT_D}$ consists of the pairs at a distance in the closure
of $D$ in $(0,\infty)$, together with all singletons if $\inf D=0$. We
use the word ``avoids'' for $\cTbar$ as well: a set avoids $\cTbar$ if
it contains no member of $\cTbar$. If $\cTbar$ contains a singleton,
only the empty set avoids it.

\subsection{Three densities}

For a finite set $P\subset\R^2$ let $\alpha(P;\cT)$ be the largest size
of a subset of $P$ avoiding $\cT$.

\begin{definition}\label{def:densities}
For a forbidden family $\cT$ put
\begin{align*}
 m(\cT)&=\sup\{p(\{0\}):\ p\in\cM(\cT)\},\\
 a(\cT)&=\sup\{p(\{0\}):\ p\in\cP(\cT)\},\\
 \alpha_0(\cT)&=\inf\Bigl\{\frac{\alpha(P;\cT)}{|P|}:\
     P\subset\R^2\text{ finite and nonempty}\Bigr\}.
\end{align*}
We write $m_1=m(\cT_1)$.
\end{definition}

Lemma~\ref{lem:m-bounded} shows that for a bounded family, $m(\cT)$ is
the supremum of the densities of periodic measurable sets avoiding
$\cT$ and the supremum of the upper Banach densities of measurable sets
avoiding $\cT$. In particular $m_1$ is the usual supremal density of
measurable $1$-avoiding planar sets.

\begin{lemma}[\CL]\label{lem:three-densities}
The class $\cP(\cT)$ is compact in the topology of pointwise convergence
on finite probes, and the supremum defining $a(\cT)$ is attained.
Moreover
\[
 m(\cT)\le a(\cT)\le\alpha_0(\cT).
\]
\end{lemma}

\begin{proof}
The class $\cP(\cT)$ is a closed subset of
$[0,1]^{\operatorname{Fin}(\R^2)}$: normalization, the zeros on $\cT$,
the isometry equalities, and each inclusion--exclusion inequality are
closed conditions involving only finitely many coordinates. Tychonoff's
theorem applies, and the singleton probability is a continuous
coordinate function. The first inequality holds because
$\cM(\cT)\subseteq\cP(\cT)$. For the second, let $p\in\cP(\cT)$ and let
$P$ be a finite nonempty set. The pattern distribution $\pi_P^p$ is
carried by subsets of $P$ avoiding $\cT$, and the expected number of
occupied points is $|P|\,p(\{0\})$. Hence
$|P|\,p(\{0\})\le\alpha(P;\cT)$.
\end{proof}

Here and below, the \emph{finite-probe topology} is the topology of
simultaneous convergence of pattern probabilities on every fixed finite
collection of probes. It agrees with the coordinate topology on the
inclusion probabilities, by finite inclusion--exclusion. A closure
statement means approximation on any prescribed finite list. It may be
expressed using nets; no countable exhaustion of the real plane or
convergence of a single sequence on all probes is asserted.

\section{Measurable laws}\label{sec:abstract}

All statements in this section are classical; no radial rigidity
theorem is used.

\subsection{The canonical process}

The pattern distributions \eqref{eq:mobius} are consistent under
restriction. They determine a canonical \emph{Radon} probability measure
$\mu_p$ on the compact space $K=\{0,1\}^{\R^2}$. Indeed, they define a
positive functional on the continuous cylinder functions; Stone--Weierstrass
and the Riesz representation theorem give the unique Radon extension.
The coordinates $f_x(\omega)=\omega(x)$ satisfy
$p(X)=\E\prod_{x\in X}f_x$. Every motion acts by a measure-preserving
homeomorphism. No joint measurability in $(x,\omega)$ is asserted here.

If $p$ vanishes on $\cT$, the measure $\mu_p$ is concentrated on
configurations that avoid $\cT$. Each event that a specified member of
$\cT$ is fully occupied is an open cylinder of measure zero. Any compact
subset of the union of all these cylinders has a finite subcover and
hence measure zero. Radon inner regularity then gives measure zero to
the whole open union. This argument avoids an invalid uncountable
intersection of almost-sure assertions.

Write $U_t$ for translation on $L^2(\mu_p)$, with $U_tf_x=f_{x+t}$.
The two-point function
\begin{equation}\label{eq:C}
 C_p(x)=\E[f_0f_x]=p(\{0,x\})
\end{equation}
has $C_p(0)=d$. It is radial and positive definite, since its finite
matrices are Gram matrices. In particular,
\begin{equation}\label{eq:L2-cont}
 \norm{f_x-f_y}_2^2=2\bigl(d-C_p(y-x)\bigr).
\end{equation}

\subsection{An exact criterion}

\begin{theorem}[Measurable-realization criterion; \CL]\label{thm:criterion}
For $p\in\cP$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $p$ is measurable, that is, $p=p_B$ for a random set $B$ with
      jointly measurable membership map;
\item $C_p(x)\to d$ as $x\to0$;
\item the map $x\mapsto f_x$ is continuous from $\R^2$ to $L^2(\mu_p)$.
\end{enumerate}
The realization in \textup{(i)} can be made on the original probability
space, agreeing with $f_x$ almost surely at each fixed $x$.
\end{theorem}

\begin{proof}
The equivalence of (ii) and (iii) follows from \eqref{eq:L2-cont}. Suppose
(i) holds, and let $F(x,\omega)=\one_B(x,\omega)$. For a fixed bounded
square $Q$, stationarity gives
\[
 2|Q|\bigl(d-C_p(h)\bigr)
   =\E\int_Q|F(x+h)-F(x)|\,dx.
\]
For every sample, local $L^1$ translation continuity makes the integral
tend to zero as $h\to0$. Dominated convergence proves (ii).

Now suppose (ii) holds. Choose countable-valued Borel maps $q_n:\R^2\to
\Q^2$ with $|q_n(x)-x|$ uniformly small enough that
$\E|f_{q_n(x)}-f_x|^2<2^{-4n}$. The fields $f_{q_n(x)}(\omega)$ are
jointly measurable. Their pointwise limit where it exists, and zero
otherwise, defines a jointly measurable binary field $F$. For each fixed
$x$, the Borel--Cantelli lemma gives $F(x)=f_x$ almost surely. Hence the
random set $\{x:F(x,\omega)=1\}$ has the finite-dimensional laws of $p$.
\end{proof}

\begin{remark}\label{rem:versions}
Agreement at each fixed coordinate implies simultaneous agreement on
every fixed countable probe. It does not assert that the original
uncountable sample configuration is unchanged everywhere. We distinguish
the canonical Radon coordinate law from the law of a measurable set
modulo plane null sets; each has its own role in the arguments below.
\end{remark}

\begin{remark}[The same construction for any binary field]
\label{rem:any-field}
The proof of \textup{(ii)}$\Rightarrow$\textup{(i)} uses two
properties of the binary field $(f_x)$ and nothing else: its
two-dimensional laws are invariant under translations, and
$\E|f_x-f_y|^2\to0$ as $y\to x$. It therefore applies to every binary
field with these properties on any probability space, and it produces
the jointly measurable set on that same space. We use it in this form
in Section~\ref{sec:envelope}, for a field that is defined on the
canonical space of $p$ but is not its coordinate field.

That a stochastically continuous process has a jointly measurable
modification is classical; see Doob~\cite[Chapter~II, \S2]{Doob}.
\end{remark}

\begin{example}[A law without a measurable realization; \CL]
\label{ex:thinning}
Let $B_0$ be an invariant random measurable set of positive density
$a$, and retain each occupied point independently with probability
$\theta\in(0,1)$. At the level of finite-dimensional laws,
\[
 p_\theta(X)=\theta^{|X|}p_{B_0}(X).
\]
This is a law of density $\theta a$, and it vanishes on every
forbidden family on which $p_{B_0}$ vanishes. For $x\ne0$ its two-point
function is $\theta^2p_{B_0}(\{0,x\})$, whose limit at zero is
$\theta^2a<\theta a$. Theorem~\ref{thm:criterion} rules out a
measurable realization of $p_\theta$. The independently thinned
abstract sample should therefore not be treated as a measurable random
subset of the plane. The simplest instance takes for $B_0$ the whole
plane: then the indicators $f_x$ are independent with mean $\theta$.
\end{example}

\subsection{Probability zero and avoidance}

A measurable law is a statement about finite-dimensional probabilities.
The next proposition turns the equations $p(T)=0$ into a statement
about the samples.

\begin{proposition}[Density points; \CL]\label{prop:avoidance}
Let $B$ be an invariant random measurable set and let $B^*(\omega)$ be
the set of Lebesgue density points of $B(\omega)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The membership map of $B^*$ is jointly measurable, and for every
fixed $x$ we have $\one_{B^*}(x)=\one_B(x)$ almost surely. Hence
$p_{B^*}=p_B$.
\item For every forbidden family $\cT$, the law $p_B$ vanishes on $\cT$
if and only if, almost surely, $B^*$ avoids $\cTbar$.
\end{enumerate}
Consequently a law belongs to $\cM(\cT)$ if and only if it is the law of
an invariant random measurable set all of whose samples avoid $\cTbar$.
A measurable law vanishing on $\cT$ vanishes on every member of
$\cTbar$ with at least two points, and if $\cTbar$ contains a
singleton, every law in $\cM(\cT)$ has density zero.
\end{proposition}

\begin{proof}
\textup{(i)} The density-point operation is jointly measurable, using
shrinking-ball averages. The random local $L^1$ class of
$F=\one_B$ has an invariant law. To see this without any path-space
assumption, take mixed moments of its integrals over finitely many
bounded rectangles $Q_1,\ldots,Q_m$, with sides in any directions.
Fubini expresses them through the finite-dimensional laws of $F$, and
the invariance of these laws shows that the mixed moments over
$gQ_1,\ldots,gQ_m$ equal those over $Q_1,\ldots,Q_m$ for every
$g\in\cG$. These bounded random variables are determined by their
moments, and the countable family of integrals over rational rectangles
determines the local $L^1$ class. Membership in the
set of density points is a jointly Borel function of the point and the
local $L^1$ class, and the construction is equivariant. Since it changes
each sample on a plane null set, invariance and Fubini give
$\Prob(x\in B^*)=d$ for every fixed $x$.

For that fixed $x$, the averages
\[
 M_r(x)=\frac1{|D_r|}\int_{x+D_r}F(y)\,dy
\]
over the disk $D_r$ of radius $r$ converge to $F(x)$ in $L^1$ of the
probability space as $r\to0$, by the stochastic continuity in
Theorem~\ref{thm:criterion}. A subsequence converges almost surely. On
$\{x\in B^*\}$, these averages tend to one, so $\one_{B^*}(x)\le F(x)$
almost surely. Equality of their expectations yields
$\one_{B^*}(x)=F(x)$ almost surely. Consequently all finite-dimensional
laws are preserved.

\textup{(ii)} Suppose that $p_B$ vanishes on $\cT$. Fix $k$ and let
$\cT^{(k)}\subset(\R^2)^k$ be the set of $k$-tuples $(t_1,\ldots,t_k)$
of distinct points with $\{t_1,\ldots,t_k\}\in\cT$. For such a tuple
and a bounded square $Q$, Fubini and invariance give
\[
 \E\int_Q\prod_{i=1}^kF(x+t_i)\,dx=\int_Q p_B(\{x+t_1,\ldots,x+t_k\})\,dx=0 .
\]
Choose a countable dense subset of each $\cT^{(k)}$ and a countable
exhaustion of the plane by squares. Outside one null event, the integral
$\int_Q\prod_iF(x+t_i)\,dx$ vanishes for all these tuples and squares.
For each fixed sample the integral is continuous in
$(t_1,\ldots,t_k)\in(\R^2)^k$, by local $L^1$ translation continuity and
the inequality
$|\prod_ia_i-\prod_ib_i|\le\sum_i|a_i-b_i|$ for numbers in $[0,1]$.
Thus, outside the null event, it vanishes for every tuple in the closure
of $\cT^{(k)}$, for every $k$ and every square.

Take a sample outside the null event, and suppose that $B^*$ contains a
member $T'$ of $\cTbar$. By the definition of the closure, $T'$ is the
set of entries of a tuple $(t_1,\ldots,t_k)$ in the closure of
$\cT^{(k)}$ for some $k$. Each $t_i$ is a density point of $B$. Hence
the set of $x\in D_r$ with $x+t_i\notin B$ has measure $o(r^2)$ as
$r\to0$, for each $i$, and the set of $x\in D_r$ with $x+t_i\in B$ for
all $i$ has positive measure for small $r$. This contradicts the
vanishing of the integral over a square containing $D_r$.

Conversely, if $B^*$ almost surely avoids $\cTbar$, then for $T\in\cT$
we get $p_B(T)=p_{B^*}(T)=0$ by \textup{(i)}, since $T\in\cTbar$.

For the consequences, replace $B$ by $B^*$, and by the empty set on the
null event where $B^*$ does not avoid $\cTbar$. If $\cTbar$ contains a
singleton, $B^*$ is almost surely empty, so $d=\Prob(0\in B^*)=0$.
\end{proof}

For laws that are not measurable we have no such statement in general.
For families of pairs the closure is again free, by a different
argument; see Corollary~\ref{cor:distance-sets}.

\subsection{Periodic approximation}
\label{sec:periodic}

We next record a classical approximation statement in the form needed
below. It concerns the entire membership pattern on a probe, not only
its all-occupied event. Random placement of a deterministic periodic
set always includes the same group $\cK$ of rotations or orthogonal
transformations used to define the laws.

\begin{theorem}[Periodic approximation; \CL]
\label{thm:periodic-patterns}
Let $\cT$ be a bounded forbidden family and let $p\in\cM(\cT)$.
For every finite list of finite probes $X_1,\ldots,X_m\subset\R^2$ and every
$\delta>0$, there is a deterministic periodic measurable set $A$ avoiding
$\cTbar$ such that
\[
 \TV\bigl(\pi_{X_i}^{p_A},\pi_{X_i}^{p}\bigr)<\delta
 \qquad(1\le i\le m).
\]
No ergodicity assumption is required.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:avoidance}, $p=p_B$ for an invariant random
measurable set $B$ whose samples avoid $\cTbar$. Put
$c=1+\sup_{T\in\cT}\diam T$, with $c=1$ for the empty family; every
member of $\cTbar$ has diameter less than $c$. Ignore empty probes, whose pattern laws are deterministic.
Translate each remaining probe so that it contains the origin, carrying
its pattern labels along, and put $M=\max_i\diam(X_i)$. Fix $L>2M$ and
sample $N=k^2$ independent copies $B_j$ of $B$. Retain
$B_j\cap[0,L]^2$ from each sample. Place these patches in a $k\times k$
array of square slots of side $L+c$, and repeat the array periodically.
The resulting set $A$ avoids $\cTbar$: each patch avoids $\cTbar$,
translates of members of $\cTbar$ are members, and distinct patches are
separated by distance at least $c$, including across opposite sides of
the fundamental domain, so no set of diameter less than $c$ meets two
patches.

Write $Q^-=[M,L-M]^2$. If the anchor of a rotated probe lies in the translate of
$Q^-$ inside a patch, all of its points remain in that patch. For each $i,j$, let
$Z_{ij}$ be the probability vector on subsets of $X_i$ obtained by averaging the
membership pattern in $B_j$ over a uniform anchor in $Q^-$ and an independent uniform
$R\in\cK$. Thus, for $Y\subseteq X_i$,
\[
 Z_{ij}(Y)=\frac1{(L-2M)^2}\int_{Q^-}\int_{\cK}
 \one_{\{\{x\in X_i:t+Rx\in B_j\}=Y\}}\,dR\,dt.
\]
Invariance of the law of $B$ gives $\E Z_{ij}=\pi_{X_i}^{p}$.
For the periodic mosaic, the fraction of good anchors is
\[
 a_L=\frac{(L-2M)^2}{(L+c)^2}.
\]
Consequently, for some probability vector $\nu_i$ accounting for the other anchors,
\[
 \pi_{X_i}^{p_A}=a_L\frac1N\sum_{j=1}^N Z_{ij}+(1-a_L)\nu_i.
\]
It follows that
\[
 \TV\bigl(\pi_{X_i}^{p_A},\pi_{X_i}^{p}\bigr)
 \le a_L\TV\!\left(\frac1N\sum_{j=1}^N Z_{ij},\pi_{X_i}^{p}\right)+(1-a_L).
\]
Choose $L$ so that $1-a_L<\delta/2$. For this fixed $L$, the strong law applied to
the finitely many coordinates of all the vectors $Z_{ij}$ gives a realization,
with $k$ sufficiently large, for which every remaining term is below $\delta/2$.
\end{proof}

For $Q_L=[-L/2,L/2]^2$, define upper Banach density by
\[
 \overline d_{\mathrm B}(A)
 =\limsup_{L\to\infty}\sup_{t\in\R^2}
       \frac{|A\cap(t+Q_L)|}{L^2}.
\]

\begin{lemma}[The measurable density of a bounded family; \CL]
\label{lem:m-bounded}
Let $\cT$ be a bounded forbidden family. The following four numbers
coincide:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $m(\cT)$;
\item the supremum of the densities of periodic measurable sets
      avoiding $\cTbar$;
\item the supremum of the densities of periodic measurable sets
      avoiding $\cT$;
\item the supremum of $\overline d_{\mathrm B}(A)$ over measurable sets
      $A$ avoiding $\cT$.
\end{enumerate}
If moreover $\inf_{T\in\cT}\diam T>0$, then $m(\cT)>0$.
\end{lemma}

\begin{proof}
Clearly $\textup{(b)}\le\textup{(c)}\le\textup{(d)}$. For
$\textup{(d)}\le\textup{(c)}$, cut a large square of almost maximal
occupied fraction from a measurable set avoiding $\cT$, surround it
with a corridor wider than $\sup_{T\in\cT}\diam T$, and repeat
periodically. The result avoids $\cT$, and the density loss tends to
zero with the side length; compare \cite[Lemma~4.2]{CDMVZ}. For
$\textup{(c)}\le\textup{(a)}$, a periodic measurable set $A$ avoiding
$\cT$ has a measurable random-placement law $p_A$ that vanishes on
$\cT$, and $p_A(\{0\})$ is its density. Finally
$\textup{(a)}\le\textup{(b)}$ is Theorem~\ref{thm:periodic-patterns}
applied to the singleton probe. For the last assertion, open disks of
diameter less than $\inf_T\diam T$, centred at the points of a lattice
whose minimal distance exceeds $2\sup_T\diam T$, form a periodic set of
positive density avoiding $\cT$.
\end{proof}

This is the familiar finite-configuration density setting underlying the
GFCN method; see \cite{ACMVZ,MRVZ,DV,CDMVZ}. For an unbounded family we use
Definition~\ref{def:densities} as it stands.

\section{The measurable envelope of an arbitrary law}\label{sec:envelope}

No forbidden family appears in this section. The construction has two
steps. First, average the membership indicators
$f_x$ at many distinct points very close to $x$, and take an $L^2$ limit
$g_x\in[0,1]$. Then keep $x$ whenever this limiting value is positive:
\begin{equation}\label{eq:envelope-formula}
 b_x=\one_{\{g_x>0\}}.
\end{equation}
The work is to prove that these limits exist for every input law. The
following external theorem supplies the required information about
two-point correlations. We then prove the remaining steps.

\subsection{The external radial input}

\begin{theorem}[Radial rigidity; \HN]\label{thm:radial}
Every radial positive-definite function $C:\R^2\to\R$, without any
measurability assumption, has a unique decomposition
\begin{equation}\label{eq:radial-decomp}
 C(x)=G(x)+J\one_{\{0\}}(x),
\end{equation}
where $J\ge0$ and $G$ is continuous, radial, and positive definite on
$\R^2$.
\end{theorem}

This is the case $F=\R$ and $n=2$ of
\cite[Theorem~6.1]{HNfinite}. That theorem is stated for any subfield
$F\subseteq\R$ closed under positive square roots, explicitly including
$\R$ itself. Its full-real scope matters here: projecting only onto
continuity along a specified countable field would not by itself identify
the factor needed for arbitrary real probes.

For Lebesgue measurable $C$ the decomposition is Crum's theorem
\cite{Crum}. The content of Theorem~\ref{thm:radial} is that no
measurability is needed. In \cite{HNfinite} it is deduced from a
rigidity theorem for rotation-invariant measures on the character
group of a discrete plane, \cite[Theorem~2.1]{HNfinite}. That theorem
extends \cite[Theorem~2.3]{HNold} from the plane over the real
algebraic numbers to planes over arbitrary countable ordered fields
closed under positive square roots. Both preprints are unrefereed.
Every statement marked \HN\ below is conditional on
\cite[Theorems~2.1 and~6.1]{HNfinite}, which we use as stated and do
not reprove.

\subsection{The continuous factor}

Fix a law $p$ and its canonical process. Define the closed subspace
\[
 \cH_c=\{v\in L^2(\mu_p):\norm{U_hv-v}_2\to0\text{ as }h\to0\}.
\]

\begin{lemma}[Continuous factor; \CL]\label{lem:factor}
There is a translation- and $\cK$-invariant sub-$\sigma$-algebra $\cF_c$
such that $\cH_c=L^2(\cF_c)$. Hence the orthogonal projection $P$ onto
$\cH_c$ is conditional expectation onto $\cF_c$.
\end{lemma}

\begin{proof}
The space $\cH_c$ contains constants and is closed in $L^2$. It is stable
under Lipschitz compositions and under products of bounded members.
Let $\cF_c$ consist of the events whose indicators belong to $\cH_c$,
including completed null events. Complementation, finite intersection,
and increasing union show that it is a $\sigma$-algebra. Lipschitz
approximations to threshold indicators show that every real member of
$\cH_c$ is $\cF_c$-measurable. Conversely, simple-function approximation
puts all of $L^2(\cF_c)$ in $\cH_c$.
Translations preserve $\cH_c$ because they commute. Rotations and
reflections preserve it by the relation $V_RU_hV_R^{-1}=U_{Rh}$.
Thus the factor and its orthogonal projection have the stated invariance.
\end{proof}

The lemma is the standard continuous-factor argument; see also
\cite[Lemma~4.1]{HNold} and \cite[Lemma~7.2]{HNfinite}.
What the radial theorem adds is an identification of the projection of
each coordinate by arbitrarily small spatial averages.

\begin{proposition}[Local averages and the continuous projection; \HN]
\label{prop:averages}
Apply Theorem~\ref{thm:radial} to $C_p$, and put $g_x=Pf_x$. Then
$0\le g_x\le1$, $\E g_x=d$, and
\begin{align}
 \E[g_xg_y]&=\E[f_xg_y]=G(y-x),\label{eq:projected-pair}\\
 \E[(f_x-g_x)(f_y-g_y)]&=J\one_{\{x=y\}},\label{eq:residual}\\
 J&=d-\E g_0^2=\E[g_0(1-g_0)].\label{eq:J}
\end{align}
Moreover, choose finite arrays of nonzero vectors $z_{n,j}$, globally
distinct across all $(n,j)$, with $1\le j\le N_n$, $N_n\to\infty$, and
$\max_j|z_{n,j}|\to0$. For every fixed $x$,
\begin{equation}\label{eq:local-averages}
 \frac1{N_n}\sum_{j=1}^{N_n}f_{x+z_{n,j}}
       \longrightarrow g_x\qquad\text{in }L^2.
\end{equation}
\end{proposition}

\begin{proof}
Write $A_n=N_n^{-1}\sum_j f_{z_{n,j}}$. In the scalar products
$\langle A_n,A_m\rangle$, the $G$-part tends to $G(0)$ as
$n,m\to\infty$. The spike contributes $J/N_n$ when $n=m$ and zero
otherwise. Thus $(A_n)$ is Cauchy in $L^2$; write its limit as $g$.
Taking translates in the same calculation gives
\[
 \langle U_xg,U_yg\rangle=G(y-x).
\]
For completeness, at a nonzero fixed separation the spike contributes
nothing for all sufficiently large $n,m$, since both averaging arrays
shrink to zero; at separation zero the preceding calculation applies.
Continuity of $G$ gives $g\in\cH_c$.

For any $v\in\cH_c$,
\[
 \langle A_n-f_0,v\rangle
 =\left\langle f_0,\frac1{N_n}\sum_jU_{-z_{n,j}}v-v\right\rangle
 \longrightarrow0.
\]
Hence $g=Pf_0$. Translating proves \eqref{eq:local-averages}.
Conditional expectation gives $0\le g_x\le1$ and $\E g_x=d$.
The covariance formula and orthogonality of $P$ give
\eqref{eq:projected-pair} and \eqref{eq:residual}. Setting $x=y=0$
gives \eqref{eq:J}.
\end{proof}

The second half of this proof does not use Theorem~\ref{thm:radial}:
whenever the averages in \eqref{eq:local-averages} converge in $L^2$ to
a member of $\cH_c$, the limit is $Pf_x$. We use this remark to compute
$g$ in examples.

\subsection{Support extraction and leastness}

\begin{theorem}[Measurable envelope; \HN]\label{thm:envelope}
There is a canonical map $\cR:\cP\to\cM$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $p\st\cR(p)$ for every $p\in\cP$.
\item If $q\in\cM$ and $p\st q$, then $\cR(p)\st q$.
\item $\cR$ is monotone and idempotent. Moreover,
      $\cR(p)=p$ if and only if $p\in\cM$.
\item If $d=p(\{0\})$ and $s=\cR(p)(\{0\})$, then for every finite $X$,
\begin{equation}\label{eq:envelope-TV}
 \TV(\pi_X^p,\pi_X^{\cR(p)})\le |X|(s-d),
 \qquad 0\le\cR(p)(X)-p(X)\le |X|(s-d).
\end{equation}
\end{enumerate}
Explicitly, $\cR(p)$ is the law of the binary field
$b_x=\one_{\{g_x>0\}}$, where $g_x=\E[f_x\mid\cF_c]$, and
$s=\Prob(g_0>0)$.
\end{theorem}

The result controls the whole distribution of the occupied subset of
$X$, including events specifying both occupied and unoccupied points.

\begin{proof}
Define $b_x=\one_{\{g_x>0\}}$. Since $g_x=\E[f_x\mid\cF_c]$,
\[
 \E[f_x\one_{\{g_x=0\}}]=\E[g_x\one_{\{g_x=0\}}]=0,
 \qquad f_x\le b_x\quad\text{almost surely}.
\]
The field $b$ is motion invariant in law,
since the factor and the projection commute with motions. Each $b_x$
is bounded and $\cF_c$-measurable, so it belongs to $\cH_c$, and
$b_x=U_xb_0$. Hence $x\mapsto b_x$ is continuous into $L^2$.
Theorem~\ref{thm:criterion}, in the form of
Remark~\ref{rem:any-field}, produces on the same probability space a
jointly measurable random set $B$ agreeing with $b_x$
almost surely at each fixed $x$. Define $\cR(p)=p_B$.

The construction is canonical. The joint laws of every finite collection
of local averages in \eqref{eq:local-averages} are determined by $p$.
Their $L^2$ limits determine the finite-dimensional laws of $g$, and
these determine those of $\one_{\{g>0\}}$. The projection identifies the
same limits for every admissible averaging array. In particular, neither
the chosen process representation nor a choice of measurable version
affects $\cR(p)$.

The inequalities $f_x\le b_x$ hold simultaneously on every fixed finite
probe, proving $p\st\cR(p)$. Suppose now that $q\in\cM$ and $p\st q$.
Lemma~\ref{lem:coupling} gives a coupling of their canonical processes,
say $F_x\le Q_x$. The local averages of $F$ converge in $L^2$ to $g_x$,
with the marginal projection pulled back to this coupling. Those of $Q$
converge in $L^2$ to $Q_x$, by
Theorem~\ref{thm:criterion}. Taking limits in the ordered averages gives
$g_x\le Q_x$ almost surely for each fixed $x$. Since $Q_x$ is binary,
$\one_{\{g_x>0\}}\le Q_x$ almost surely. Consequently $\cR(p)\st q$.
The coupling need not itself be invariant under motions.

If $p\st q$, then $p\st\cR(q)$, and leastness gives
$\cR(p)\st\cR(q)$. A measurable law is fixed by the construction because
all its coordinate functions already belong to $\cH_c$. Conversely,
every fixed point is measurable by construction. Idempotence follows.

Finally, in the coupling $f_x\le b_x$ the probability of disagreement at
each fixed coordinate is $s-d$. A union bound over $X$ bounds the
probability of any disagreement by $|X|(s-d)$. The coupling inequality
for total variation proves \eqref{eq:envelope-TV}, as well as its
one-sided inclusion-probability bound.
\end{proof}

Thus $\cR$ is a closure operation on the partially ordered class
$(\cP,\st)$, with fixed points exactly $\cM$. The word ``least''
refers to this order, not to an arbitrary choice of a small increase in
density.

The label on Theorem~\ref{thm:envelope} is conservative. The field
$g_x=Pf_x$, the field $b_x=\one_{\{g_x>0\}}$, its measurability, the
comparison $p\st\cR(p)$, the characterization of the fixed points and
the bound \eqref{eq:envelope-TV} are obtained without
Theorem~\ref{thm:radial}. Our proofs of leastness and of monotonicity
use it, through the convergence of the local averages in
\eqref{eq:local-averages}, and so does the identity
\eqref{eq:projected-pair}, on which Section~\ref{sec:inheritance} depends.

\begin{example}[Why inclusion probabilities give a weaker order; \HN]
\label{ex:two-orders}
Return to the independently thinned law $p_\theta$ of
Example~\ref{ex:thinning}. Its continuous projection is
$g_x=\theta\one_{B_0}(x)$, so $\cR(p_\theta)=p_{B_0}$. One way to
verify the projection is to use \eqref{eq:local-averages}: conditional
on $B_0$, the independent thinning errors have average variance at most
$1/N_n$, and the remaining local averages converge to
$\theta\one_{B_0}(x)$.

Now take $B_0$ with probability $\theta$, and the empty set otherwise.
This gives a measurable law $q$ with
\[
 q(X)=\theta p_{B_0}(X)\ge\theta^{|X|}p_{B_0}(X)=p_\theta(X)
 \quad(X\ne\varnothing).
\]
Nevertheless its density is $\theta a<a$, the density of
$\cR(p_\theta)$. Hence the envelope is \emph{not} the least measurable
majorant in the order comparing only the numbers $p(X)$.
\end{example}

\subsection{Two quantitative facts}

Fix a law $p$ and retain the notation
\[
 d=p(\{0\})=\E g_0,\qquad
 s=\cR(p)(\{0\})=\Prob(g_0>0),\qquad
 J=d-\E g_0^2.
\]

\begin{lemma}[\HN]\label{lem:density-chain}
For every law,
\begin{equation}\label{eq:density-chain}
 d\le s\le1,\qquad
 s-d=\E\bigl[(1-g_0)\one_{\{g_0>0\}}\bigr],\qquad
 d^2\le s\,(d-J).
\end{equation}
In particular $s\ge d^2/(d-J)$ when $d>0$.
\end{lemma}

\begin{proof}
The first two relations are immediate from $d=\E g_0$ and
$s=\Prob(g_0>0)$. Cauchy--Schwarz on the support of $g_0$ gives
\[
 d^2=\bigl(\E[g_0\one_{\{g_0>0\}}]\bigr)^2
 \le \Prob(g_0>0)\,\E g_0^2=s(d-J).
\]
For $d>0$, the denominator $d-J=\E g_0^2$ is positive.
\end{proof}

The bound $|X|(s-d)$ of Theorem~\ref{thm:envelope} comes from a union
bound over the points of the probe. It is nevertheless optimal.

\begin{proposition}[The factor $|X|$ is optimal; \HN]
\label{prop:sharp-k}
Let $X$ be a probe with $k\ge2$ points. For every $\varepsilon_0>0$
there is a law $p$ with $0<s-d<\varepsilon_0$ and
\[
 \cR(p)(X)-p(X)=\TV\bigl(\pi_X^p,\pi_X^{\cR(p)}\bigr)=k\,(s-d).
\]
Hence neither inequality in \eqref{eq:envelope-TV} remains true with
$c|X|$ in place of $|X|$ for any constant $c<1$.
\end{proposition}

\begin{proof}
Let $\delta_-$ and $\delta_+$ be the smallest and the largest distance
between two points of $X$. Take a periodic union of open disks of
radius $r$ centred at the points of a square lattice of side $\ell$,
where $2r<\delta_-$ and $\ell>\delta_++2r$, and let $W_0$ be this set
placed at random. Two points of $W_0$ in the same disk are closer than
$\delta_-$, and two points in different disks are farther apart than
$\delta_+$. Consequently every congruent copy of $X$ contains at most
one point of $W_0$. The density of $W_0$ is $w_0=\pi r^2/\ell^2>0$.

Fix $\theta\in(0,1)$ and, as in Example~\ref{ex:thinning}, let
$(\xi_x)$ be independent Bernoulli variables of mean $\theta$,
independent of $W_0$, at the level of finite-dimensional laws. Define
\[
 f_x=1-\one_{W_0}(x)\,\xi_x .
\]
In words, we start from the whole plane, and a point is deleted if it
lies in $W_0$ and its coin shows one. This defines a law $p$.

Its continuous projection is $g_x=1-\theta\one_{W_0}(x)$. Indeed, the
field $g$ is stochastically continuous, so its local averages converge
to $g_x$ in $L^2$. The differences
$f_x-g_x=-\one_{W_0}(x)(\xi_x-\theta)$ are uncorrelated at distinct
points and have variance at most $1/4$, so their average over $N_n$
distinct points has squared $L^2$ norm at most $1/(4N_n)$. By the remark
after Proposition~\ref{prop:averages}, the common limit $g_x$ is $Pf_x$.
Because $\theta<1$, we have $g_x>0$ everywhere. Therefore $\cR(p)$ is
the law of the whole plane, and
\[
 s=1,\qquad d=1-\theta w_0,\qquad s-d=\theta w_0 .
\]
Letting $\theta\to0$ makes $s-d$ as small as we wish.

Some point of $X$ is deleted exactly when the unique point of
$X\cap W_0$, if there is one, has its coin equal to one. The events
$\{x\in W_0\}$, $x\in X$, are disjoint, and each has probability
$w_0$. Hence
\[
 \cR(p)(X)-p(X)=1-p(X)=k\,w_0\,\theta=k\,(s-d).
\]
The total variation distance is at least the difference of the
probabilities of the pattern in which all points of $X$ are occupied,
and it is at most $k(s-d)$ by Theorem~\ref{thm:envelope}.
\end{proof}

The envelope is defined for every law. If $p$ vanishes on a forbidden
family $\cT$, nothing in this section says that $\cR(p)$ does. That
question is the subject of Section~\ref{sec:inheritance}.

\section{Pair statistics of an arbitrary law}
\label{sec:pair-statistics}

The envelope increases density and inclusion probabilities. A different
construction preserves density and all distinct-point pair statistics.
The corresponding independent-cell sampling mechanism is used in
\cite[Section~12]{HNfinite}. Again no forbidden family is involved.

\subsection{A conditional-independent proxy}

For a law $p$ with continuous fractional field $g_x$, define
\begin{equation}\label{eq:proxy-law}
 \pind(X)=\E\prod_{x\in X}g_x,\qquad
 \pi_X^{\pind}(Y)=\E\left[\prod_{x\in Y}g_x
                            \prod_{x\in X\setminus Y}(1-g_x)\right].
\end{equation}
These are the laws of conditionally independent Bernoulli draws given $g$.
They form a law: consistency is immediate from the Bernoulli
construction, and invariance from that of $g$. Furthermore, by
\eqref{eq:projected-pair},
\begin{equation}\label{eq:proxy-pairs}
 \pind(\{x\})=d,\qquad
 \pind(\{x,y\})=p(\{x,y\})\quad(x\ne y).
\end{equation}
The restriction $x\ne y$ is essential: $\E g_x^2=d-J$, whereas singleton
probabilities are $d$. The proxy depends on the distribution of $g$, not merely
its covariance, and it need not have the original higher-order probabilities.

\begin{theorem}[Realization on separated probes; \HN]
\label{thm:separated-proxy}
Let $p$ be a law and let $B$ be a jointly measurable random set with
law $\cR(p)$ constructed in Theorem~\ref{thm:envelope}. For every
$\rho>0$, there exists an invariant random measurable set
$C_\rho\subseteq B$ such that
\[
 \pi_X^{p_{C_\rho}}=\pi_X^{\pind}
\]
for every finite $X$ with distinct points at least $\rho$ apart. The equality also
holds for singleton and empty probes. In particular,
\[
 p_{C_\rho}(\{0\})=d,\qquad
 p_{C_\rho}(\{0,x\})=p(\{0,x\})\quad(|x|\ge\rho).
\]
\end{theorem}

\begin{proof}
The countable-approximation argument in Theorem~\ref{thm:criterion} also
applies to the $[0,1]$-valued, $L^2$-continuous field $g$. Use its jointly
measurable version; this preserves every fixed finite-dimensional law.
Independently of $(g,B)$,
choose a uniform $R\in\cK$, a uniform
$T\in[0,\ell)^2$, and independent uniform variables $(U_z)_{z\in\Z^2}$,
where $\sqrt2\ell<\rho$. Use the half-open cells
$R(T+\ell z+[0,\ell)^2)$, and let $z(x)$ be the cell index of $x$. Define
\[
 C_\rho=\{x\in B:U_{z(x)}<g_x\}.
\]
This is jointly measurable and is a subset of $B$.
The marked grid is stationary and isotropic: translations change the offset modulo
the lattice and permute the independent marks, while multiplication of $R$ by an
element of $\cK$ preserves its Haar law.

For a fixed $\rho$-separated probe, its points occupy different cells for every
grid realization. Conditional on the grid and $(g,B)$, their marks are independent.
At every fixed point, $\one_B(x)g_x=g_x$ almost surely. Therefore the conditional
Bernoulli calculation, followed by expectation, gives exactly
\eqref{eq:proxy-law}. This proves equality of the entire pattern distributions.
\end{proof}

\begin{corollary}[Periodic approximation of the proxy and of pair data;
 \HN]
\label{cor:proxy-periodic}
For every law $p$, its proxy $\pind$ belongs to the finite-probe closure
of the laws of deterministic periodic measurable sets. Consequently,
every law can be approximated arbitrarily well by such periodic laws on
any finite collection of singleton and two-point probes.
\end{corollary}
\begin{proof}
For a given finite list of probes, choose $\rho$ smaller than every nonzero separation
within them. Theorem~\ref{thm:separated-proxy} realizes their proxy pattern laws
exactly by $C_\rho$. Apply Theorem~\ref{thm:periodic-patterns} with the
empty family, and then use \eqref{eq:proxy-pairs} for the final
assertion.
\end{proof}

\begin{remark}[Two different notions of closure; \HN]
\label{rem:two-closures}
The order-theoretic closure operation $\cR$ should be distinguished from
finite-probe topological closure. In fact, $\cM$ is not closed in the
finite-probe topology, and $\cR$ is not continuous in that topology.
To see this, the independently thinned law $p_\theta$ of
Example~\ref{ex:thinning} is its own conditional-independent proxy:
its projected field is $\theta\one_{B_0}$. It is therefore a finite-probe
limit of periodic laws by Corollary~\ref{cor:proxy-periodic}, although
it has no measurable realization. The operation $\cR$ fixes each of
those periodic laws but sends $p_\theta$ to $p_{B_0}\ne p_\theta$.
\end{remark}

\subsection{Large displacements and harmonic inequalities}

Let $J_0$ be the Bessel function of order zero.

\begin{proposition}[Spectral representation; \HN]
\label{prop:spectral}
Let $p$ be a law and write $C_p=G+J\one_{\{0\}}$ as in
Proposition~\ref{prop:averages}. There is a finite positive Borel
measure $\kappa$ on $[0,\infty)$, of total mass $d-J$, with
\[
 p(\{0,x\})=\int_{[0,\infty)}J_0(t|x|)\,d\kappa(t)\quad(x\ne0),
 \qquad \kappa(\{0\})\ge d^2 .
\]
Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $p(\{0,x\})\to\kappa(\{0\})\ge d^2$ as $|x|\to\infty$. In
particular, if $d>0$ then $p(\{0,x\})>0$ for all sufficiently large
$|x|$.
\item Let $c_0$ and $c_r$, for $r$ in a finite set $S$ of positive
radii, be real numbers with
$c_0+\sum_{r\in S}c_rJ_0(tr)\ge0$ for all $t\ge0$. Then
\[
 c_0\,(d-J)+\sum_{r\in S}c_r\,C_p(r)\ \ge\
 \Bigl(c_0+\sum_{r\in S}c_r\Bigr)d^2 ,
\]
where $C_p(r)$ denotes the value of $C_p$ at distance $r$.
\end{enumerate}
\end{proposition}

\begin{proof}
The function $G$ is continuous and positive definite, so by Bochner's
theorem it is the Fourier transform of a finite positive measure on
$\R^2$. Since $G$ is radial, this measure is invariant under rotations,
and averaging the exponentials over circles gives
$G(x)=\int_{[0,\infty)}J_0(t|x|)\,d\kappa(t)$ for a finite positive
measure $\kappa$ of total mass $G(0)=d-J$. The mass $\kappa(\{0\})$ is
the limit of the averages of $G$ over large disks, because the average
of $x\mapsto J_0(t|x|)$ over the disk of radius $\varrho$ tends to zero
as $\varrho\to\infty$ for every $t>0$. Since $G(x)=\E[g_0g_x]$ and
translations act continuously on $\cH_c$, the mean ergodic theorem
identifies this limit with $\E Z^2$, where $Z$ is the projection of
$g_0$ onto the translation-invariant vectors. As $\E Z=d$, we get
$\kappa(\{0\})\ge d^2$.

\textup{(i)} For every $t>0$ we have $J_0(t|x|)\to0$ as
$|x|\to\infty$, and $|J_0|\le1$. Dominated convergence gives
$G(x)\to\kappa(\{0\})$.

\textup{(ii)} Integrate the assumed inequality against $\kappa$. The
left side becomes $c_0(d-J)+\sum_rc_rG(r)$. The integrand is
nonnegative, and at $t=0$ it equals $c_0+\sum_rc_r$, so the integral is
at least $\kappa(\{0\})(c_0+\sum_rc_r)\ge d^2(c_0+\sum_rc_r)$.
\end{proof}

For a measurable law $J=0$, and \textup{(ii)} is the Fourier-analytic
constraint in the linear programming bounds for sets avoiding
distances; see \cite{ACMVZ} and the references there. Laws that are not
measurable therefore satisfy the same constraints with $d-J$ in place
of $d$ in the first term, and a fortiori with $d$ itself when
$c_0\ge0$. Assertion \textup{(i)} may be compared with the theorem that
a measurable planar set of positive upper density contains pairs at all
sufficiently large distances \cite{FM,Bourgain,FKW}: here the
conclusion is about the two-point probabilities of an arbitrary law.
Section~\ref{sec:distance-sets} uses both assertions.

\subsection{Higher-order probabilities can change}

\begin{proposition}[Failure of higher-order preservation; \CL]
\label{prop:proxy-counterexample}
There is a law $p$ for which
$p(X)\ne\pind(X)$ on a three-point configuration $X$.
\end{proposition}

\begin{proof}
Let $\chi$ be Haar-random in the compact dual of the discrete additive group
$\R^2$, and let $U$ be an independent uniform point of $\T$.
With $\theta=1/3$, set $f_x=\one_{[0,\theta)}(U+\chi(x))$.
The process is stationary because replacing $x$ by $x+t$ replaces $U$ by
$U+\chi(t)$, preserving its conditional uniform law. It is isotropic because
precomposition of $\chi$ by an orthogonal transformation preserves Haar measure.
For nonzero $v$, evaluation at $v$ maps the dual onto $\T$; ordinary linear
characters already realize every value. Hence $\chi(v)$ is uniform, and the
variables at any two distinct points are independent Bernoulli-$\theta$.

The average of $f$ over $N$ distinct points therefore has mean $\theta$
and variance $\theta(1-\theta)/N$. By the remark after
Proposition~\ref{prop:averages}, the continuous projection is the
constant $g_x=\theta$, and $\pind(X)=\theta^{|X|}$.

For the progression $0,v,2v$ with $v\ne0$, write $a=U$ and
$b=U+\chi(v)$. These are independent uniform circle variables and the
third phase is $2b-a$. Within $[0,\theta)^2$, all three phases belong
to $[0,\theta)$ precisely when $a/2\le b<(a+\theta)/2$; no wrapping
contributes. Thus
\[
 p(\{0,v,2v\})=\frac{\theta^2}{2}
 =\frac1{18}\ne\theta^3=\frac1{27}=\pind(\{0,v,2v\}).\qedhere
\]
\end{proof}

The same happens inside a forbidden family. Let $B_0$ be an
independent invariant random measurable set of positive density and
replace $f_x$ by $\one_{B_0}(x)f_x$. The new law vanishes wherever
$p_{B_0}$ does, its continuous projection is $\theta\one_{B_0}(x)$, and
its probability on $\{0,v,2v\}$ is $(\theta^2/2)\,p_{B_0}(\{0,v,2v\})$,
against $\theta^3p_{B_0}(\{0,v,2v\})$ for its proxy. The factor
$p_{B_0}(\{0,v,2v\})$ is positive for short $v$, by stochastic
continuity.

This example separates the original law from its conditional-independent proxy.
It is not a counterexample to periodic approximation of the original law.
Whether every law belongs to the finite-probe closure of periodic laws
is not settled by the arguments here. Section~\ref{sec:triangles}
contains a second example of this kind, at unit triangles, where the
difference between $p(X)$ and $\pind(X)$ is the difference between zero
and a positive number.

\section{The GFCN method for an arbitrary forbidden family}
\label{sec:every-family}

We return to a forbidden family $\cT$. The geometric fractional
chromatic number (GFCN) method bounds the density of a measurable set
avoiding $\cT$ by a linear program on a finite point set. It was
introduced in \cite{ACMVZ} for unit distances, developed in
\cite{MRVZ,DV}, and formulated for general forbidden configurations in
\cite{CDMVZ}. This section states the method in the language of laws
and answers three questions about it, for an arbitrary family: which
objects the method tests, what its bounds converge to, and what it says
about two-point probabilities. All statements in this section are
classical; no radial rigidity theorem is used. They do use that we work
in the plane, through the amenability of the motion group.

\subsection{The method}\label{sec:gfcn-method}

Let $A$ be a periodic measurable set avoiding $\cT$, of density $d$,
and let $P\subset\R^2$ be a finite nonempty set, called the
\emph{probe}. Place the probe at random as in \eqref{eq:pA}, and let
$I$ be the set of the points of $P$ that land in $A$. The distribution
of the random subset $I\subseteq P$ depends on $A$, but it always has
the following two properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $I$ avoids $\cT$.
\item If $Y,Z\subseteq P$ are congruent, that is, $Z=gY$ for some
      $g\in\cG$, then $\Prob(Y\subseteq I)=\Prob(Z\subseteq I)$.
\end{enumerate}
Property \textup{(b)} for singletons says that every point of $P$
belongs to $I$ with the same probability; this probability is $d$.

The \emph{GFCN program on $P$} maximizes $d$ over all probability
distributions on the subsets of $P$ that have properties \textup{(a)}
and \textup{(b)}. Such a distribution is called a \emph{feasible
solution}, and $d$ is the common probability of its singletons. Let
$\agf(P;\cT)$ be the optimal value. The optimum exists because the
feasible region is a closed subset of a finite probability simplex. It
is positive: the uniform distribution on the singleton subsets is
feasible.

For every law $p\in\cP(\cT)$, the pattern distribution $\pi^p_P$ is a
feasible solution with $d=p(\{0\})$: property \textup{(a)} holds
because $p$ vanishes on $\cT$, and property \textup{(b)} holds because
$\Prob(Y\subseteq I)=p(Y)$ and $p$ is invariant. Hence, for every probe
$P$,
\begin{equation}\label{eq:gfcn-bound}
 m(\cT)\ \le\ a(\cT)\ \le\ \agf(P;\cT).
\end{equation}
We call $\agf(P;\cT)$ the \emph{GFCN bound} of the probe $P$.

In \cite{ACMVZ} the program is written for unit distances and
$\cK=\mathrm O(2)$, in terms of weights. Every subset $S\subseteq P$
containing no unit pair receives a weight $w(S)\ge0$. The weights of
the sets containing a given point add up to $1$, and the sets
containing $Y$ have the same total weight as the sets containing $Z$
whenever $Y$ and $Z$ are congruent. The least possible total weight is
the \emph{geometric fractional chromatic number} $\chi_{gf}(P)$
\cite[Definition~2]{ACMVZ}. Dividing the weights by their total gives a
feasible solution in which $d$ is the reciprocal of the total weight,
and every feasible solution with $d>0$ arises in this way. Therefore
\[
 \agf(P;\cT_1)=\frac1{\chi_{gf}(P)}\qquad\text{for }\cK=\mathrm O(2),
\]
and \eqref{eq:gfcn-bound} is the bound $m_1\le1/\chi_{gf}(P)$ of
\cite[Corollary~2]{ACMVZ}. For a general family and
$\cK=\mathrm O(2)$, the number $\agf(P;\cT)$ is the number
$\Gamma_{\cT}(P)$ of \cite[Definition~3.2]{CDMVZ}.

Here are three examples, all with $\cK=\mathrm O(2)$. For unit pairs
and the three vertices of a unit triangle as the probe, a subset
avoiding $\cT_1$ has at most one point. The three singletons have
probability $d$ each, so $3d\le1$ and $\agf(P;\cT_1)=1/3$. For unit
pairs and the $27$-point probe of \cite{MRVZ}, the GFCN bound is $1/4$.
Adding two points to this probe gives a GFCN bound below $1/4$
\cite{DV}, and hence $m_1<1/4$. This inequality was first proved in
\cite{ACMVZ}, where the constraints of the program on a probe are
combined with Fourier analysis; see
Section~\ref{sec:pair-data-laws}. For unit triangles, the $14$-point
probe of \cite[proof of Theorem~1.2]{CDMVZ} has GFCN bound $9/16$.

Laws are exactly the objects that the method tests. Let $p$ be a
function on the finite subsets of the plane with $p(\varnothing)=1$.
Then $p$ is a law vanishing on $\cT$ if and only if, for every probe
$P$, the numbers $p(Y)$ with $Y\subseteq P$ are the probabilities
$\Prob(Y\subseteq I)$ of a feasible solution of the GFCN program on
$P$. One direction was shown above. For the other, a distribution with
these probabilities exists on every probe, which is the nonnegativity
\eqref{eq:mobius}; property \textup{(a)} on the probe $P=T$ gives
$p(T)=0$ for $T\in\cT$; and property \textup{(b)} on the probe
$X\cup gX$ gives $p(gX)=p(X)$. So a law in $\cP(\cT)$ is a feasible
solution on every probe, chosen so that the solution on a probe $P$
and the solution on a smaller probe $P'\subseteq P$ give the same
probabilities to the subsets of $P'$. The number $a(\cT)$ is the
supremum of $d$ over such choices, whereas the GFCN bound of a probe
uses a feasible solution on that probe alone.
Theorem~\ref{thm:finite-programs} shows that nothing is lost in the
limit.

\subsection{Symmetrization}

A feasible solution on a probe $P$ has property \textup{(b)} only for
the subsets of $P$. The next lemma produces a law from a consistent
family with no invariance at all. The later statements of this section
use the plane only through this lemma.

\begin{lemma}[Symmetrization; \CL]\label{lem:symmetrization}
Let $q$ be a consistent family vanishing on $\cT$. There is a law
$p\in\cP(\cT)$ such that
\[
 \inf_{x\in\R^2}q(\{x\})\ \le\ p(\{0\})\ \le\ \sup_{x\in\R^2}q(\{x\}),
\]
and such that $p(X)=c$ for every probe $X$ with $q(gX)=c$ for all
$g\in\cG$.
\end{lemma}

\begin{proof}
The group $\cG$, regarded as a discrete group, is amenable: its
subgroup $\R^2\rtimes\mathrm{SO}(2)$ has index at most two, and in that
subgroup the translations form an abelian normal subgroup with abelian
quotient $\mathrm{SO}(2)$ \cite[Appendix~G]{BHV}. Let $\mathsf M$ be a
right-invariant mean on the bounded functions on $\cG$: a positive,
linear, normalized functional with
$\mathsf M_g[\varphi(gh)]=\mathsf M_g[\varphi(g)]$ for all $h\in\cG$.
Define
\[
 p(X)=\mathsf M_g\bigl[q(gX)\bigr].
\]
Right invariance gives $p(hX)=p(X)$ for $h\in\cG$. Each of the
remaining requirements is a linear equality or inequality among finitely
many values $q(gY)$, valid for every $g$ because $g$ maps members of
$\cT$ to members of $\cT$: for instance
$\pi^p_X(Y)=\mathsf M_g[\pi^q_{gX}(gY)]\ge0$. A mean is positive, linear
and normalized, so $p$ satisfies the same requirements. The bounds on
$p(\{0\})$ and the last assertion follow in the same way.
\end{proof}

\subsection{The limit of the GFCN bounds}

Recall that $\alpha(P;\cT)$ is the largest size of a subset of $P$
avoiding $\cT$. The random subset $I$ of a feasible solution on $P$ has
expected size $d|P|$ and at most $\alpha(P;\cT)$ points, so the GFCN
bound of a probe is at most the ratio $\alpha(P;\cT)/|P|$. It can be
smaller: for the $27$-point probe of \cite{MRVZ} the GFCN bound is
$1/4$, while the ratio is at least $7/27$, because $\alpha(P;\cT_1)$
is an integer not smaller than $27/4$. The next theorem says that the
GFCN bounds and the ratios nevertheless have the same infimum over all
probes, and that this infimum is the largest density of a law.

\begin{theorem}[Limit of the GFCN bounds; \CL]
\label{thm:finite-programs}
Let $\cT$ be any forbidden family. For every finite nonempty
$P\subset\R^2$,
\begin{equation}\label{eq:sandwich}
 a(\cT)\ \le\ \agf(P;\cT)\ \le\ \frac{\alpha(P;\cT)}{|P|},
\end{equation}
and
\[
 a(\cT)=\inf_P\agf(P;\cT)=\alpha_0(\cT).
\]
The value $\agf(P;\cT)$ is nonincreasing under inclusion of $P$. Thus,
as $P$ increases through the directed family of all finite subsets of
the plane, the GFCN bounds decrease to $a(\cT)$.
\end{theorem}

\begin{proof}
The first inequality in \eqref{eq:sandwich} is \eqref{eq:gfcn-bound}.
Summing the singleton probabilities of a feasible solution over the
points of $P$ gives the expected size of the random subset, which is at
most $\alpha(P;\cT)$; this is the second inequality. A feasible
solution on a probe restricts to a feasible solution on every smaller
probe, which shows monotonicity. Taking infima in \eqref{eq:sandwich}, it remains to prove
$a(\cT)\ge\alpha_0(\cT)$. Write $\alpha_0=\alpha_0(\cT)$.

\emph{Step 1: translations.} Let $H\subset\R^2$ be finite and
$\varepsilon>0$. The subgroup of $\R^2$ generated by $H$ is finitely
generated and torsion-free, hence free abelian; let $e_1,\ldots,e_r$ be
a basis, and put
\[
 S_N=\Bigl\{\sum_{i=1}^rn_ie_i:\ 0\le n_i<N\Bigr\}.
\]
Then $|S_N|=N^r$, and $|(S_N+h)\,\triangle\,S_N|\le c_hN^{r-1}$ for
each $h\in H$, with $c_h$ depending only on the coordinates of $h$ in
the basis. Fix $N$ so large that
$|(S_N+h)\,\triangle\,S_N|\le\varepsilon|S_N|$ for all $h\in H$, write
$S=S_N$, and let $I\subseteq S$ be a largest subset avoiding $\cT$, so
that $|I|\ge\alpha_0|S|$. Define
\[
 q_{H,\varepsilon}(X)=\frac{1}{|S|}\,\#\{s\in S:\ s+X\subseteq I\}.
\]
This is the inclusion function of the random set $I-s$, with $s$
uniform in $S$. It is therefore a consistent family, it vanishes on
$\cT$ because translates of members of $\cT$ are members and $I$ avoids
$\cT$, and $q_{H,\varepsilon}(\{0\})=|I|/|S|\ge\alpha_0$. For $h\in H$
and every probe $X$,
\[
 \bigl|q_{H,\varepsilon}(X+h)-q_{H,\varepsilon}(X)\bigr|
 \le\frac{|(S+h)\,\triangle\,S|}{|S|}\le\varepsilon,
\]
because $\#\{s\in S:s+h+X\subseteq I\}=\#\{s'\in S+h:s'+X\subseteq I\}$.

In the cube $[0,1]^{\operatorname{Fin}(\R^2)}$ consider the closed set
of consistent families vanishing on $\cT$ with value at least
$\alpha_0$ at $\{0\}$, and the closed sets
$\{q:|q(X+h)-q(X)|\le\varepsilon\}$ for all probes $X$, all
$h\in\R^2$ and all $\varepsilon>0$. Finitely many of these sets contain
a common point $q_{H,\varepsilon}$. By compactness there is a consistent
family $q$ vanishing on $\cT$ with $q(X+h)=q(X)$ for all $X$ and $h$,
and with $q(\{x\})=q(\{0\})\ge\alpha_0$ for every $x$.

\emph{Step 2: rotations.} Apply Lemma~\ref{lem:symmetrization} to $q$.
The resulting law $p\in\cP(\cT)$ has $p(\{0\})\ge\alpha_0$. Hence
$a(\cT)\ge\alpha_0(\cT)$.
\end{proof}

For unit pairs, the equality
$\inf_P\agf(P;\cT_1)=\alpha_0(\cT_1)$ is the averaging theorem of
\cite{MRVZ}: in the terminology used there, the finitary geometric
fractional chromatic number of the plane equals its Hall ratio. The
proof above is the same argument, and it uses nothing about the
forbidden configurations beyond their invariance. So for every family,
property \textup{(b)} strengthens the bound of a single probe but not
the limit. The equality $a(\cT)=\inf_P\agf(P;\cT)$ also follows from
compactness alone, without any averaging: impose in the cube all the
requirements of a law in $\cP(\cT)$ together with
$p(\{0\})\ge\inf_P\agf(P;\cT)$, and observe that finitely many of these
requirements involve only the points of some finite set $P$, on which
an optimal solution of the GFCN program satisfies them. That argument
is available in every dimension (Section~\ref{sec:other-dims}).

Theorem~\ref{thm:finite-programs} identifies the limit of the GFCN
bounds for every family. It is convergence of the optimal values; a
particular feasible solution on one probe need not extend to a law on
the whole plane. The question of \cite[Section~7]{CDMVZ}, for which
families the GFCN bounds converge to the measurable density, becomes
the question whether
\[
 a(\cT)=m(\cT).
\]
Section~\ref{sec:inheritance} gives a sufficient condition, which
covers all families of pairs. Section~\ref{sec:triangles} shows that
the condition fails for unit triangles.

\subsection{A covering bound}

The inequality $a(\cT)\le\alpha_0(\cT)$ has a formulation in terms of
fractional colourings. A colouring in which each point receives $j$ of
$N$ labels, such that no member of $\cT$ has a label common to all its
points, becomes a random set avoiding $\cT$ when a label is chosen
uniformly at random: the random set is the class of that label, and it
contains every point with probability $j/N$. The next corollary allows
any probability space in place of the finite set of labels. No
congruence requirement is made, and the limit of the GFCN bounds is
still an upper bound.

\begin{corollary}[Covering bound; \CL]\label{cor:covering}
Let $A$ be a random subset of the plane, on any probability space, such
that the events $\{x\in A\}$ are measurable and
$\Prob(T\subseteq A)=0$ for every $T\in\cT$. The samples may be
non-measurable sets and the law need not be invariant. Then
\[
 \inf_{x\in\R^2}\Prob(x\in A)\le a(\cT)=\alpha_0(\cT) .
\]
\end{corollary}

\begin{proof}
The function $q(X)=\Prob(X\subseteq A)$ is a consistent family
vanishing on $\cT$. Lemma~\ref{lem:symmetrization} gives a law in
$\cP(\cT)$ of density at least $\inf_xq(\{x\})$.
\end{proof}

\subsection{The two-point part of the GFCN programs}
\label{sec:pair-data-laws}

The upper bound for $m_1$ in \cite{ACMVZ} comes from a linear program
\cite[Section~6]{ACMVZ} that is larger than the GFCN program of a
probe. In it, the probabilities of the patterns on a probe $X$ are
auxiliary variables: they are tied by linear equations to the values of
the two-point function at the distances occurring in $X$, and the
two-point function is constrained at the same time to have nonnegative
Fourier coefficients. The authors
remark there that they see no direct way of eliminating the auxiliary
variables so as to obtain conditions on the two-point function alone.
This subsection describes what the elimination gives when all probes
are used.

For a finite set $X\subset\R^2$, let $\COR(X;\cT)$ be the convex hull
of the $X\times X$ matrices $\one_I\one_I^{\mathsf T}$, where $I$
ranges over the subsets of $X$ avoiding $\cT$. For the empty family
this is the Boolean quadric polytope \cite{Padberg}; in general it is
the set of matrices of one-point and two-point inclusion probabilities
of random subsets of $X$ avoiding $\cT$. Given $d\in[0,1]$ and a radial
function $C\colon\R^2\setminus\{0\}\to[0,1]$, let $M_X(d,C)$ be the
$X\times X$ matrix with diagonal entries $d$ and with entry $C(x-y)$ at
$(x,y)$ for $x\ne y$.

\begin{proposition}[Pair data of laws; \CL]\label{prop:pair-data-laws}
For $d\in[0,1]$ and a radial function
$C\colon\R^2\setminus\{0\}\to[0,1]$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $M_X(d,C)\in\COR(X;\cT)$ for every finite $X\subset\R^2$.
\item There is a law $p\in\cP(\cT)$ with $p(\{0\})=d$ and
      $p(\{0,x\})=C(x)$ for every $x\ne0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(ii)}$\Rightarrow$\textup{(i)}. The pattern distribution
$\pi_X^p$ is a probability distribution on subsets of $X$ avoiding
$\cT$, and its one-point and two-point inclusion probabilities are the
entries of $M_X(d,C)$.

\textup{(i)}$\Rightarrow$\textup{(ii)}. In the cube
$[0,1]^{\operatorname{Fin}(\R^2)}$ impose on a function $q$ the
conditions that $q$ is a consistent family vanishing on $\cT$, that
$q(\{x\})=d$ for all $x$, and that $q(\{x,y\})=C(x-y)$ for all
$x\ne y$. Finitely many of these conditions involve only the points of
some finite set $X$. By \textup{(i)} there is a probability distribution
on the subsets of $X$ avoiding $\cT$ whose one-point and two-point
inclusion probabilities are the entries of $M_X(d,C)$. Its inclusion
probabilities satisfy the selected conditions. By compactness some $q$
satisfies all of them. It need not be invariant. Apply
Lemma~\ref{lem:symmetrization}. For $x\ne0$ and $g\in\cG$ with rotation
part $R_g$ we have $q(\{g0,gx\})=C(R_gx)=C(x)$, since $C$ is radial.
Hence the law $p$ of the lemma has $p(\{0\})=d$ and $p(\{0,x\})=C(x)$.
\end{proof}

Condition \textup{(i)} is a family of finite conditions: for each $X$
it asks whether one explicit matrix lies in one explicit polytope. It
is the GFCN program on $X$ with the pattern probabilities eliminated
and only the one-point and two-point probabilities kept. Property
\textup{(b)} for singletons and pairs is expressed by the constant
diagonal and by the radial function $C$; property \textup{(b)} for
larger subsets is dropped. On a single probe, dropping it can only
enlarge the set of admissible pairs $(d,C)$. Over all probes together
nothing is gained: if \textup{(i)} holds, the law $p$ of \textup{(ii)}
gives on every probe $P$ a feasible solution of the full GFCN program
with one-point probability $d$ and two-point probabilities $C(x-y)$.
For a family of pairs, $\COR(X;\cT)$ is the face of the Boolean quadric
polytope on which the entries at the forbidden pairs are zero, so the
conditions on $(d,C)$ are the linear inequalities valid on these faces.
Theorem~\ref{thm:pair-data} shows that, for an inherited family, the
same conditions describe the two-point functions of random measurable
sets away from zero displacement.

\section{Inheritance}\label{sec:inheritance}

\subsection{When the envelope keeps a forbidden family}

\begin{theorem}[Inheritance; \HN]\label{thm:inheritance}
Let $p$ be a law with continuous projection $g_x=\E[f_x\mid\cF_c]$, and
let $\cT$ be a forbidden family. The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The envelope $\cR(p)$ vanishes on $\cT$.
\item There is a measurable law $q\in\cM(\cT)$ with $p\st q$.
\item $\E\prod_{x\in T}g_x=0$ for every $T\in\cT$.
\item The proxy $\pind$ vanishes on $\cT$.
\end{enumerate}
If they hold, then $p\in\cP(\cT)$, the envelope $\cR(p)$ is the least
element of $\{q\in\cM(\cT):p\st q\}$, and the random sets $B$ of
Theorem~\ref{thm:envelope} and $C_\rho$ of
Theorem~\ref{thm:separated-proxy} can be chosen so that all their
samples avoid $\cTbar$.
\end{theorem}

\begin{proof}
The equivalence of \textup{(c)} and \textup{(d)} is the definition
\eqref{eq:proxy-law}. Since $\cR(p)(T)=\Prob(g_x>0\text{ for all }x\in
T)$ and the variables $g_x$ are nonnegative, \textup{(a)} is equivalent
to \textup{(c)}. If \textup{(a)} holds, $q=\cR(p)$ satisfies
\textup{(b)}. If \textup{(b)} holds, leastness in
Theorem~\ref{thm:envelope} gives $\cR(p)\st q$, so
$\cR(p)(T)\le q(T)=0$ for $T\in\cT$.

Suppose the conditions hold. Then $p(T)\le\cR(p)(T)=0$ on $\cT$, and
leastness among measurable laws above $p$ gives leastness in
$\cM(\cT)$. By Proposition~\ref{prop:avoidance} we may replace $B$ by
its set of density points, and by the empty set on a null event; its
samples then avoid $\cTbar$, it still agrees with $b_x$ almost surely at
each fixed $x$, and $C_\rho\subseteq B$.
\end{proof}

\begin{definition}\label{def:inherited}
A law $p$ \emph{inherits} $\cT$ if the conditions of
Theorem~\ref{thm:inheritance} hold. A forbidden family $\cT$ is
\emph{inherited} if every law in $\cP(\cT)$ inherits it.
\end{definition}

\begin{proposition}[Which families are inherited; \HN]
\label{prop:inherited-families}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The empty family is inherited.
\item Every forbidden family consisting of pairs is inherited. In
particular $\cT_D$ is inherited for every $D\subset(0,\infty)$.
\item A union of inherited families is inherited.
\item The family $\Ttri$ of unit triangles is not inherited.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(i)} is trivial. For \textup{(ii)}, let $p\in\cP(\cT)$ and
$\{x,y\}\in\cT$. Since $x\ne y$, the identity
\eqref{eq:projected-pair} gives
\[
 \E[g_xg_y]=G(y-x)=C_p(y-x)=p(\{x,y\})=0 .
\]
For \textup{(iii)}, a law vanishing on a union vanishes on each family,
so its envelope vanishes on each family. Assertion \textup{(iv)} is
Proposition~\ref{prop:triangle-law} below.
\end{proof}

Part \textup{(ii)} is the step that the radial theorem makes possible:
the two-point function of the projected field $g$ agrees with that of
$f$ away from zero displacement, so zero products of pairs survive the
projection. For configurations of more than two points there is no such
identity; Proposition~\ref{prop:proxy-counterexample} and
Section~\ref{sec:triangles} give examples.

\begin{remark}[A threshold that always works, and why it does not help]
\label{rem:threshold}
Let $p$ be a law with $p(T)=0$ for a configuration $T$ of $k$ points.
Since $\prod_{x\in T}f_x\ge1-\sum_{x\in T}(1-f_x)$, conditioning on
$\cF_c$ gives
\[
 0=\E\Bigl[\prod_{x\in T}f_x\Bigm|\cF_c\Bigr]\ \ge\
 1-\sum_{x\in T}(1-g_x)\qquad\text{almost surely.}
\]
Hence almost surely not all $x\in T$ have $g_x>1-1/k$. So if every
member of $\cT$ has at most $k$ points, the field
$\one_{\{g_x>1-1/k\}}$ is the field of a measurable law vanishing on
$\cT$, for every $p\in\cP(\cT)$. This gives no bound on $m(\cT)$: a law
vanishing on a $k$-point configuration has density at most $1-1/k$, and
then $g_0\le1-1/k$ almost surely is possible. For pairs the threshold
$1/2$ can be lowered to $0$, by
Proposition~\ref{prop:inherited-families}\textup{(ii)}, and this is
what the consequences below use.
\end{remark}

\subsection{Extremal laws and stability}
\label{sec:stability}

\begin{theorem}[Optimal laws and stability; \HN]
\label{thm:optimal-stability}
Let $\cT$ be an inherited forbidden family, and write $m=m(\cT)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $a(\cT)=m(\cT)$. Consequently
\[
 m(\cT)=a(\cT)=\alpha_0(\cT)=\inf_P\agf(P;\cT).
\]
\item The supremum defining $m(\cT)$ is attained, and every law in
$\cP(\cT)$ of density $m$ is measurable.
\item For every $p\in\cP(\cT)$, with $d=p(\{0\})$ and
$s=\cR(p)(\{0\})$, and every finite $X$,
\begin{align}
 0\le \cR(p)(X)-p(X)&\le |X|(s-d)\le |X|(m-d),\label{eq:inclusion-stability}\\
 \TV\bigl(\pi_X^{\cR(p)},\pi_X^p\bigr)&\le |X|(s-d)\le |X|(m-d).
 \label{eq:pattern-stability}
\end{align}
\item For every $p\in\cP(\cT)$ with $d>0$,
\begin{equation}\label{eq:sharp-jump}
 J\le d\left(1-\frac dm\right).
\end{equation}
For every $d\in(0,m]$, equality is attained by a law in $\cP(\cT)$ of
density $d$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $p\in\cP(\cT)$. Its envelope belongs to $\cM(\cT)$, so
$d\le s\le m$. This gives $a(\cT)\le m(\cT)$, hence \textup{(i)} by
Lemma~\ref{lem:three-densities} and Theorem~\ref{thm:finite-programs}.
The bounds in \textup{(iii)} are \eqref{eq:envelope-TV} with $s\le m$.
By Lemma~\ref{lem:three-densities} some law in $\cP(\cT)$ has density
$a(\cT)=m$. If $d=m$, then $s=d$, so by \textup{(iii)} every finite
pattern distribution of $p$ agrees with that of $\cR(p)$. Hence
$p=\cR(p)\in\cM(\cT)$, which proves \textup{(ii)}.

For \textup{(iv)}, Lemma~\ref{lem:density-chain} gives
$d^2\le s(d-J)\le m(d-J)$; note that $m\ge d>0$. For sharpness, take a
law $p_*\in\cM(\cT)$ of density $m$, which exists by \textup{(ii)}, and
thin it as in Example~\ref{ex:thinning}:
$p_\theta(X)=\theta^{|X|}p_*(X)$ with $\theta\in[0,1]$. This law
belongs to $\cP(\cT)$ and has density $d=\theta m$. Its two-point
function away from zero is $\theta^2p_*(\{0,x\})$, whose limit at zero
is $\theta^2m$ by Theorem~\ref{thm:criterion}. Uniqueness in
\eqref{eq:radial-decomp} therefore gives
$J=\theta(1-\theta)m=d(1-d/m)$.
\end{proof}

Assertion \textup{(ii)} concerns every optimal law, not just the
existence of one optimal measurable example.

\begin{corollary}[An optimal random cover; \HN]
\label{cor:fractional}
Let $\cT$ be an inherited forbidden family. There is an invariant
random measurable set $B_*$, all of whose samples avoid $\cTbar$, with
$\Prob(x\in B_*)=m(\cT)$ for every $x\in\R^2$. Every random set $A$ as
in Corollary~\ref{cor:covering} has $\inf_x\Prob(x\in A)\le m(\cT)$:
if it contains every point with probability at least $c$, then
$c\le m(\cT)$.
\end{corollary}

\begin{proof}
Take a law in $\cP(\cT)$ of density $m(\cT)$. It is measurable by
Theorem~\ref{thm:optimal-stability}, and
Proposition~\ref{prop:avoidance} provides a realization whose samples
avoid $\cTbar$ and which agrees with the coordinate variable at every
fixed point. Its membership probability is therefore $m(\cT)$ at every
point, not only at almost every point. The second assertion is
Corollary~\ref{cor:covering} with $a(\cT)=m(\cT)$.
\end{proof}

The infimum in the second assertion cannot be replaced by a statement
at each point. For $D=[1,\infty)$ we have $m(\cT_D)=0$ by
Corollary~\ref{cor:distance-sets} below. Cover the plane by countably
many disks $A_1,A_2,\ldots$ of diameter $1/2$ and let $A=A_i$ with
probability $2^{-i}$. Then $A$ avoids $\cT_D$, and it contains every
point with positive probability.

The factor $|X|$ remains optimal inside an inherited family, arbitrarily
close to the largest density.

\begin{proposition}[The factor $|X|$ is optimal near the optimum; \HN]
\label{prop:sharp-k-constrained}
Let $\cT$ be an inherited forbidden family with $m=m(\cT)>0$, let
$k\ge2$ and $0<\eta<1$. There are a probe $X$ with $k$ points and, for
every $\varepsilon_0>0$, a law $p\in\cP(\cT)$ with $s=m$,
$0<m-d<\varepsilon_0$, and
\[
 \cR(p)(X)-p(X)\ge(1-\eta)\,k\,(m-d).
\]
The same lower bound holds for
$\TV\bigl(\pi_X^p,\pi_X^{\cR(p)}\bigr)$.
\end{proposition}

\begin{proof}
Let $B_*$ be the random set of Corollary~\ref{cor:fractional}. By
Theorem~\ref{thm:criterion}, $\Prob(0\in B_*,\ x\notin B_*)\to0$ as
$x\to0$. Choose $k$ distinct points $x_1,\ldots,x_k$ so close to one
another that
\[
 \Prob(X\subset B_*)\ \ge\ m-\sum_{i=2}^k
      \Prob(x_1\in B_*,\ x_i\notin B_*)\ \ge\ (1-\eta)m,
 \qquad X=\{x_1,\ldots,x_k\}.
\]
Let $W_0$, $w_0$ and the coins $(\xi_x)$ be as in the proof of
Proposition~\ref{prop:sharp-k}, independent of $B_*$, and define
\[
 f_x=\one_{B_*}(x)\bigl(1-\one_{W_0}(x)\,\xi_x\bigr).
\]
Since $f_x\le\one_{B_*}(x)$, this defines a law $p\in\cP(\cT)$. As in
that proof, its continuous projection is
$g_x=\one_{B_*}(x)\bigl(1-\theta\one_{W_0}(x)\bigr)$, which is positive
exactly when $x\in B_*$. Therefore $\cR(p)=p_{B_*}$ and
\[
 s=m,\qquad d=m(1-\theta w_0),\qquad m-d=\theta w_0m .
\]
On the event $X\subset B_*$, some point of $X$ is deleted exactly when
the unique point of $X\cap W_0$, if there is one, has its coin equal to
one. Hence
\[
 \cR(p)(X)-p(X)=\Prob(X\subset B_*)\cdot k\,w_0\,\theta
   \ \ge\ (1-\eta)\,m\,k\,w_0\,\theta=(1-\eta)\,k\,(m-d).
\]
The total variation distance is at least the difference of the
probabilities of the pattern in which all points of $X$ are occupied.
\end{proof}

The same order comparison applies to objectives other than density. For
a finite probe $X$, call $\Phi:2^X\to\R$ increasing if $Y\subseteq Z$
implies $\Phi(Y)\le\Phi(Z)$, and write
$F_\Phi(p)=\sum_{Y\subseteq X}\Phi(Y)\pi_X^p(Y)$. Several probes can be
combined by passing to their union.

\begin{theorem}[Increasing finite-pattern objectives; \HN]
\label{thm:increasing-objectives}
Let $\cT$ be an inherited forbidden family. For every increasing $\Phi$
on a finite probe,
\[
 \max_{p\in\cP(\cT)}F_\Phi(p)=\max_{p\in\cM(\cT)}F_\Phi(p),
\]
and if $\cT$ is bounded, both equal $\sup_AF_\Phi(p_A)$ over the
deterministic periodic measurable sets $A$ avoiding $\cTbar$. Every law
that is maximal in $\cP(\cT)$ under $\st$ is measurable. Moreover, for
every $\lambda>0$, every maximizer of $\lambda p(\{0\})+F_\Phi(p)$ over
$\cP(\cT)$ is measurable.
\end{theorem}

\begin{proof}
The functional $F_\Phi$ is continuous in finitely many coordinates of
the law, so it attains its maximum on the compact set $\cP(\cT)$. The
envelope increases $F_\Phi$ by its finite-pattern monotone coupling, and
it stays in $\cP(\cT)$ by inheritance. Hence the envelope of a
maximizer is a measurable maximizer.
Theorem~\ref{thm:periodic-patterns} approximates its pattern
distribution and therefore its objective value, proving the last
equality for bounded families.

If $p$ is maximal under $\st$ in $\cP(\cT)$, its envelope has the same
law, proving the first additional assertion. If $p$ maximizes the
augmented objective, its envelope changes the objective by at least
$\lambda(s-d)$. Thus $s=d$, and the finite-pattern coupling again gives
$p=\cR(p)$.
\end{proof}

Examples include nonnegative linear combinations of inclusion
probabilities and the probability that at least a specified number of
points of a probe are occupied. The conclusion does not apply to a
general nonmonotone objective. On the periodic side the statement is a
supremum, not a claim of exact periodic attainment.

\begin{corollary}[Periodic approximation near optimality; \HN]
\label{cor:near-optimal-periodic}
Let $\cT$ be inherited and bounded, and suppose $p\in\cP(\cT)$ has
density $m(\cT)-\varepsilon$. For every finite list of probes
$X_1,\ldots,X_n$ and every $\delta>0$, there exists a deterministic
periodic measurable set $A$ avoiding $\cTbar$ such that
\[
 \TV\bigl(\pi_{X_i}^{p_A},\pi_{X_i}^p\bigr)<|X_i|\varepsilon+\delta,
 \qquad
 -\delta<p_A(X_i)-p(X_i)<|X_i|\varepsilon+\delta.
\]
In particular, every law of density $m(\cT)$ in $\cP(\cT)$ is in the
finite-probe closure of the laws of periodic sets avoiding $\cTbar$.
\end{corollary}
\begin{proof}
Approximate the envelope law by Theorem~\ref{thm:periodic-patterns} and use
\eqref{eq:inclusion-stability}--\eqref{eq:pattern-stability}.
\end{proof}

\subsection{Which densities and two-point functions occur}
\label{sec:pair-data}

For an inherited family the two-point data of laws, described in
Proposition~\ref{prop:pair-data-laws}, are also the two-point data of
measurable random sets, except at zero displacement.

\begin{theorem}[Densities and two-point functions; \HN]
\label{thm:pair-data}
Let $\cT$ be an inherited forbidden family, for example the empty
family or a family of pairs. For $d\in[0,1]$ and a radial function
$C\colon\R^2\setminus\{0\}\to[0,1]$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $M_X(d,C)\in\COR(X;\cT)$ for every finite $X\subset\R^2$.
\item There is a law $p\in\cP(\cT)$ with $p(\{0\})=d$ and
      $p(\{0,x\})=C(x)$ for every $x\ne0$.
\item For every $\rho>0$ there is an invariant random measurable set
      $B$, all of whose samples avoid $\cTbar$, with $p_B(\{0\})=d$ and
      $p_B(\{0,x\})=C(x)$ for every $|x|\ge\rho$.
\end{enumerate}
If $\cT$ is bounded, they are also equivalent to:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,resume]
\item For every finite $F\subset\R^2\setminus\{0\}$ and every
      $\delta>0$ there is a deterministic periodic measurable
      set $A$ avoiding $\cTbar$ with $|p_A(\{0\})-d|<\delta$ and
      $|p_A(\{0,x\})-C(x)|<\delta$ for every $x\in F$.
\end{enumerate}
If \textup{(i)}--\textup{(iii)} hold and $d>0$, then $C$ extends to a
continuous positive definite function $G$ on $\R^2$, and
\[
 0\le d-G(0)\le d\left(1-\frac d{m(\cT)}\right).
\]
Moreover, there is an invariant random measurable set $B$ avoiding
$\cTbar$ with $p_B(\{0\})=d$ and $p_B(\{0,x\})=C(x)$ for
\emph{every} $x\ne0$ if and only if \textup{(i)} holds and $C(x)\to d$
as $x\to0$.
\end{theorem}

\begin{proof}
\textup{(i)}$\Leftrightarrow$\textup{(ii)} is
Proposition~\ref{prop:pair-data-laws}.

\textup{(ii)}$\Rightarrow$\textup{(iii)}. The law $p$ inherits $\cT$.
Take the set $C_\rho$ of Theorem~\ref{thm:separated-proxy}, chosen as
in Theorem~\ref{thm:inheritance} so that its samples avoid $\cTbar$,
and use \eqref{eq:proxy-pairs}.

\textup{(iii)}$\Rightarrow$\textup{(i)}. Fix a finite $X$ and choose
$\rho$ smaller than the distance between any two points of $X$. The
law $p_B$ of \textup{(iii)} vanishes on $\cT$, so its matrix of
one-point and two-point probabilities on $X$ belongs to $\COR(X;\cT)$,
and this matrix is $M_X(d,C)$.

\textup{(iii)}$\Rightarrow$\textup{(iv)} for bounded $\cT$. Choose
$\rho$ smaller than the length of every vector in $F$ and apply
Theorem~\ref{thm:periodic-patterns} to the probes $\{0\}$ and
$\{0,x\}$, $x\in F$.

\textup{(iv)}$\Rightarrow$\textup{(i)}. Fix a finite $X$ and let $F$ be
the set of differences of distinct points of $X$. For a periodic
measurable set $A$ avoiding $\cTbar$, the matrix with entries
$p_A(\{x,y\})$ belongs to $\COR(X;\cT)$. Its diagonal entries are
$p_A(\{0\})$ and its other entries are $p_A(\{0,y-x\})$. By
\textup{(iv)} these matrices come arbitrarily close to $M_X(d,C)$, and
$\COR(X;\cT)$ is closed.

The extension $G$ and the bound on $d-G(0)$ are
Theorem~\ref{thm:radial} and
Theorem~\ref{thm:optimal-stability}\textup{(iv)}, applied to the law
$p$ of \textup{(ii)}: there $C_p=G+J\one_{\{0\}}$ and $d-G(0)=J$. For
the last assertion, the law of such a set $B$ belongs to $\cM(\cT)$, so
it satisfies \textup{(i)}, and Theorem~\ref{thm:criterion} gives
$C(x)\to d$. Conversely, if \textup{(i)} holds and $C(x)\to d$, the law
$p$ of \textup{(ii)} is measurable by Theorem~\ref{thm:criterion}, and
Proposition~\ref{prop:avoidance} gives a realization avoiding $\cTbar$.
\end{proof}

By \textup{(iii)}, the two-point functions of laws in $\cP(\cT)$ and of
measurable random sets avoiding $\cT$ coincide outside every
neighbourhood of zero displacement. In particular, every relation among
$d$ and the values of $C$ at finitely many nonzero displacements that
holds for all invariant random measurable sets avoiding $\cT$ also
holds for all pairs satisfying \textup{(i)}. The only property of
measurable random sets that \textup{(i)} does not imply is the
continuity $C(x)\to d$ at zero, and the defect $d-G(0)$ is at most
$d(1-d/m(\cT))$. It vanishes at the largest density.

Two limitations should be kept in mind. The theorem concerns random
sets, which form a convex class. A single periodic set satisfies
further conditions that are not closed in the finite-probe topology,
such as \eqref{eq:periodic-pairmean} below. And the theorem does not
extend to three-point data, by
Proposition~\ref{prop:proxy-counterexample}.

\section{Distance sets}\label{sec:distance-sets}

Let $D\subset(0,\infty)$ be any set of distances, and let $\cT_D$ be the
family of pairs of points whose distance belongs to $D$. No
measurability or closedness of $D$ is assumed. Write
$\overline D_+$ for the closure of $D$ in $(0,\infty)$, and abbreviate
$m(D)=m(\cT_D)$, $a(D)=a(\cT_D)$, $\alpha_0(D)=\alpha_0(\cT_D)$. The
family $\cT_D$ is bounded exactly when $D$ is bounded.

\begin{corollary}[Distance sets; \HN]\label{cor:distance-sets}
For every $D\subset(0,\infty)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The family $\cT_D$ is inherited. Hence
Theorems~\ref{thm:optimal-stability}, \ref{thm:increasing-objectives}
and \ref{thm:pair-data}, Corollary~\ref{cor:fractional} and
Proposition~\ref{prop:sharp-k-constrained} hold for $\cT=\cT_D$, and
Corollary~\ref{cor:near-optimal-periodic} holds when $D$ is bounded.
\item $m(D)=a(D)=\alpha_0(D)=\inf_P\agf(P;\cT_D)$, the maximal density
is attained by an invariant random measurable set avoiding every
distance in $\overline D_+$, and every law of density $m(D)$ vanishing
on $\cT_D$ is measurable.
\item Every law vanishing on $\cT_D$ vanishes on
$\cT_{\overline D_+}$.
\item If $\inf D=0$ or $\sup D=\infty$, every law vanishing on $\cT_D$
has density zero, and all the numbers in \textup{(ii)} are zero.
\end{enumerate}
\end{corollary}

\begin{proof}
\textup{(i)} is Proposition~\ref{prop:inherited-families}, and
\textup{(ii)} is Theorem~\ref{thm:optimal-stability} with
Corollary~\ref{cor:fractional}. For \textup{(iii)} and \textup{(iv)},
let $p$ vanish on $\cT_D$ and write $C_p=G+J\one_{\{0\}}$. The
continuous function $G$ vanishes at all $x$ with $|x|\in D$, hence at
all $x$ with $|x|\in\overline D_+$, which is \textup{(iii)}. If
$\inf D=0$, continuity gives $G(0)=0$, so $\E g_0^2=0$ and
$d=\E g_0=0$. If $\sup D=\infty$, then $p(\{0,x\})=0$ for arbitrarily
large $|x|$, and Proposition~\ref{prop:spectral}\textup{(i)} gives
$d^2\le0$.
\end{proof}

The equality $\alpha_0(D)=m(D)$ in \textup{(ii)} is known. For
$D=\{1\}$ it was established in \cite{Ducz,GalanFD,LiSu}. For arbitrary
$D$, in every dimension at least two and for partial colourings with
any number of colours, it is part of \cite[Theorem~1.1]{HNfinite},
which also contains the statement that the closure of $D$ is free for
measurable sets. That $m(D)=0$ when $D$ is unbounded or accumulates at
zero is shown in \cite{HNfinite} using Bukh's theorem \cite{Bukh}; for
measurable sets and unbounded $D$ it also follows from
\cite{FM,Bourgain,FKW}. The optimal-reward conclusion in
\cite[Corollary~8.5]{HNfinite} explicitly identifies occupancy with a
continuous-factor variable at optimality, for invariant laws on the
plane over a countable field. Corollary~\ref{cor:distance-sets} is the
full-plane formulation for individual laws: it treats all real probes
in the same coupling, and \textup{(iii)} and \textup{(iv)} hold for
every law, measurable or not.

\subsection{Distance one}

For $D=\{1\}$ the family is the family $\cT_1$ of unit pairs, and
$m(\cT_1)=m_1$. In this case the results read as follows. No law
vanishing on unit pairs has $d>m_1$, and every such law with $d=m_1$ is
the law of an invariant random measurable $1$-avoiding set. If
$d\ge m_1-\varepsilon$, passing to the envelope changes the probability
of any event about membership of $k$ specified points by at most
$k\varepsilon$, and the envelope is again $1$-avoiding. The diagonal
jump satisfies $J\le d(1-d/m_1)$. Some probability measure on
measurable $1$-avoiding sets covers every point of the plane with
probability exactly $m_1$, and no probability measure on arbitrary
$1$-avoiding sets covers every point with probability at least $c$ for
a constant $c>m_1$.

With finitely many labels the infimum of $N/j$ over the fractional
colourings described before Corollary~\ref{cor:covering} equals $1/m_1$
by \cite[Corollary~13.5]{HNfinite}. Corollary~\ref{cor:fractional} says
that this value is attained once the labels are allowed to form a
probability space. We do not know whether it is attained with finitely
many labels. It is attained if some periodic set of density exactly
$m_1$ is a union of cells of a grid, by the translation argument in the
proof of \cite[Corollary~13.5]{HNfinite}.

\begin{remark}[The convergence of the GFCN bounds to $m_1$ is
known]\label{rem:gfcn-known}
For unit pairs, $\alpha(P;\cT_1)$ is the independence number of the
unit-distance graph on $P$, and \eqref{eq:sandwich} reads
\[
 m_1\ \le\ \agf(P;\cT_1)\ \le\ \frac{\alpha(P;\cT_1)}{|P|}.
\]
The first inequality is classical: restrict to $P$ the random-placement
law of a periodic set of density close to $m_1$. The infimum of the
right-hand side over $P$ equals $m_1$ by \cite{Ducz,GalanFD,LiSu} and
\cite[Theorem~1.1]{HNfinite}, and this gives
$\inf_P\agf(P;\cT_1)=m_1$ at once. What the present paper adds at the
level of the GFCN bounds is that their limit is the maximum of
$p(\{0\})$ over laws, for every forbidden family, and
Theorem~\ref{thm:pair-data}, which identifies their two-point data.
\end{remark}

\begin{example}[Harmonic inequalities for laws vanishing on unit pairs;
\HN]
\label{ex:harmonic}
Let $p$ be a law vanishing on $\cT_1$ with $d>0$. Apply
Proposition~\ref{prop:spectral}\textup{(ii)} with $S=\{1\}$, $c_0=1$
and $c_1=1/|\min J_0|$. Since $C_p(1)=0$ and $|\min J_0|<0.4028$,
\[
 \frac{d^2}{d-J}\ \le\ \frac{|\min J_0|}{1+|\min J_0|}\ <\ 0.288 .
\]
Lemma~\ref{lem:density-chain} and
Theorem~\ref{thm:optimal-stability} bound the same quantity by
$s\le m_1$, which is stronger; the point of the example is that the
Fourier-analytic method applies to laws that are not measurable as
well.
\end{example}

\section{Unit triangles}\label{sec:triangles}

Let $\Ttri$ be the family of vertex sets of equilateral triangles of
side one. It is bounded, and it is invariant under reflections, so the
numbers $a(\Ttri)$ and $m(\Ttri)$ do not depend on the choice of $\cK$:
the average of a law and its mirror image is a law of the same density.

\subsection{What the general results give}

\begin{proposition}[\CL]\label{prop:triangle-general}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\displaystyle \frac12\ \le\ m(\Ttri)\ \le\ a(\Ttri)
 =\alpha_0(\Ttri)=\inf_P\agf(P;\Ttri)\ \le\ \frac9{16}$.
\item Every law $p$ vanishing on $\Ttri$ satisfies
$p(\{0,u\})\le d/2$ for every unit vector $u$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(i)} The equalities are Theorem~\ref{thm:finite-programs}. The
upper bound is the value $9/16$ of the GFCN program on the
$14$-point configuration of \cite[proof of Theorem~1.2]{CDMVZ},
together with \eqref{eq:sandwich}. That program is the one for
$\cK=\mathrm O(2)$; the bound holds for $\cK=\mathrm{SO}(2)$ as well,
because $a(\Ttri)$ does not depend on $\cK$. For the lower bound take
the union
$S$ of the open horizontal strips $\{\,j\sqrt3<x_2<j\sqrt3+\sqrt3/2\,\}$,
$j\in\Z$, of density $1/2$; see \cite[Section~6]{CDMVZ}. To see that
$S$ avoids $\Ttri$, project the vertices of a unit triangle to the
vertical axis. The three differences of the projections are, up to
sign, the cosines of the angles between the edges and the vertical
direction. These three angles differ by multiples of $60^\circ$ modulo
$180^\circ$, so one cosine has absolute value at least $\sqrt3/2$ and
the other two have absolute value at most $\sqrt3/2$. The first fact
shows that no open strip of width $\sqrt3/2$ contains the three
vertices. The second shows that consecutive projections differ by at
most $\sqrt3/2$, whereas points in different strips differ by more than
$\sqrt3/2$ in the vertical coordinate.

\textup{(ii)} Put $\omega=e^{i\pi/3}$ and identify $\R^2$ with $\C$.
For each $j$, the points $0$, $\omega^ju$, $\omega^{j+1}u$ form a unit
triangle. On the event that $0$ is occupied, no two cyclically
consecutive points among $\omega^ju$, $0\le j\le5$, are both occupied,
so at most three of the six are occupied. Taking expectations,
$\sum_{j}p(\{0,\omega^ju\})\le3d$, and the six terms are equal.
\end{proof}

It is conjectured in \cite{CDMVZ} that $m(\Ttri)=1/2$. By
Theorem~\ref{thm:finite-programs}, bounds obtained from finite
configurations, with or without the congruence constraints of the
linear programs, converge to $a(\Ttri)$. Such bounds can therefore
prove the conjecture only if $a(\Ttri)=1/2$ as well.

\subsection{A law vanishing on unit triangles whose envelope is the
plane}

Identify $\R^2$ with $\C$, put $\omega=e^{i\pi/3}$, and let
$\Z[\omega]=\Z+\Z\omega$ be the triangular lattice; recall
$\omega^2=\omega-1$ and $\overline\omega=1-\omega$. Let
\[
 \Tw=\C/\Z[\omega],\qquad \varpi\colon\C\to\Tw
\]
be the quotient torus and the quotient map, and let $\lambda$ be the
Haar probability measure of $\Tw$. Multiplication by $\omega$ maps
$\Z[\omega]$ onto itself, so it acts on $\Tw$, and $\Tw$ is a module
over the ring $\Z[\omega]$. Let $\Gamma$ be the group of all
$\Z[\omega]$-linear maps $\chi\colon\C\to\Tw$, that is, the additive
maps with $\chi(\omega z)=\omega\chi(z)$. No continuity is required.
It is a closed subgroup of the compact group $\Tw^{\,\C}$. Let
\[
 S=\varpi\bigl(\{z\in\C:|z|<1/6\}\bigr),\qquad
 \lambda(S)=\frac{\pi/36}{\sqrt3/2}=\frac{\pi}{18\sqrt3}=0.1007\ldots
\]

\begin{proposition}[Unit triangles are not inherited; \CL]
\label{prop:triangle-law}
Let $\chi$ be Haar-distributed in $\Gamma$, let $U$ be uniform in
$\Tw$, let $\psi$ be uniform in $[0,2\pi)$, all independent, and put
$\gamma=e^{i\psi}/2$. Define
\[
 f_z=\one_S\bigl(U+\chi(z)+\varpi(\gamma z^2)\bigr)\qquad(z\in\C).
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The finite-dimensional distributions of $(f_z)$ form a law
$p_\triangle$, for either choice of $\cK$, of density
$d_\triangle=\pi/(18\sqrt3)$.
\item For $z\ne w$ the variables $f_z$ and $f_w$ are independent.
Hence $p_\triangle(\{0,x\})=d_\triangle^2$ for all $x\ne0$.
\item The law $p_\triangle$ vanishes on $\Ttri$. In fact no sample of
$(f_z)$ has $f=1$ at all three vertices of a unit triangle.
\item The continuous projection of $p_\triangle$ is the constant
$g_z=d_\triangle$. Its envelope $\cR(p_\triangle)$ is the law of the
whole plane, and its proxy is the law of independent coins of mean
$d_\triangle$. In particular
$\E[g_xg_yg_z]=d_\triangle^3>0=p_\triangle(\{x,y,z\})$ for every unit
triangle $\{x,y,z\}$.
\item The only measurable law $q$ with $p_\triangle\st q$ is the law
of the whole plane. In particular no law in $\cM(\Ttri)$ lies above
$p_\triangle$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first note that for every $v\ne0$ the variable $\chi(v)$ is uniform
in $\Tw$. Evaluation at $v$ is a continuous homomorphism from $\Gamma$
to $\Tw$, so it suffices to see that it is onto. The complex numbers
form a vector space over the field $\Q(\omega)$. Given
$\tau=\varpi(c)$, define $\chi(qv)=\varpi(qc)$ for $q\in\Q(\omega)$ and
$\chi=0$ on a complementary $\Q(\omega)$-subspace. This $\chi$ is
$\Z[\omega]$-linear and $\chi(v)=\tau$. In the same way, if
$y_1,\ldots,y_n$ are linearly independent over $\Z[\omega]$, then they
are linearly independent over $\Q(\omega)$, the values of $\chi$ on the
lines $\Q(\omega)y_i$ can be prescribed separately, and
$(\chi(y_1),\ldots,\chi(y_n))$ is uniform in $\Tw^{\,n}$.

\textup{(ii)} Fix $z\ne w$ and condition on $\psi$. The phases are
$\Phi_z=U+\chi(z)+\varpi(\gamma z^2)$ and
$\Phi_w=\Phi_z+\chi(w-z)+\varpi(\gamma(w^2-z^2))$. Since $U$ is uniform
and independent of $\chi$, the phase $\Phi_z$ is uniform and
independent of $\chi$. Since $\chi(w-z)$ is uniform, the pair
$(\Phi_z,\Phi_w)$ is uniform in $\Tw^2$. So $f_z$ and $f_w$ are
independent with mean $\lambda(S)$.

\textup{(i)} The family of finite-dimensional distributions of a
process is consistent. For invariance under a translation
$z\mapsto z+t$, write
\[
 U+\chi(z+t)+\varpi\bigl(\gamma(z+t)^2\bigr)
 =\bigl[U+\chi(t)+\varpi(\gamma t^2)\bigr]
  +\bigl[\chi(z)+\varpi(2\gamma tz)\bigr]+\varpi(\gamma z^2).
\]
The map $z\mapsto\varpi(2\gamma tz)$ belongs to $\Gamma$, so the second
bracket is again Haar-distributed in $\Gamma$, and the first bracket is
uniform and independent of it. For a rotation $z\mapsto e^{i\phi}z$,
the map $z\mapsto\chi(e^{i\phi}z)$ is $\Z[\omega]$-linear and
Haar-distributed, and $\gamma e^{2i\phi}$ has the law of $\gamma$. For
the reflection $z\mapsto\overline z$, let $\sigma$ be the automorphism
of $\Tw$ induced by complex conjugation; it preserves $S$ and
$\lambda$. Then
$f_{\overline z}=\one_S\bigl(\sigma U+\sigma\chi(\overline z)
+\varpi(\overline\gamma z^2)\bigr)$, the map
$z\mapsto\sigma\chi(\overline z)$ is $\Z[\omega]$-linear and
Haar-distributed, and $\overline\gamma$ has the law of $\gamma$.

\textup{(iii)} Label the vertices of a unit triangle counterclockwise
as $P$, $P+v$, $P+\omega v$, with $|v|=1$. Put
$W=U+\chi(P)+\varpi(\gamma P^2)$ and
$t=\chi(v)+\varpi(2\gamma Pv+\gamma v^2)$. The phase at $P+v$ is
$W+t$. Using $\chi(\omega v)=\omega\chi(v)$ and
$\omega^2-\omega=-1$, the phase at $P+\omega v$ is
\[
 W+\omega\chi(v)+\varpi\bigl(2\gamma P\omega v+\gamma\omega^2v^2\bigr)
 =W+\omega t-\varpi(\gamma v^2).
\]
Suppose that the first two phases lie in $S$: $W=\varpi(a)$ and
$W+t=\varpi(b)$ with $|a|,|b|<1/6$. Then $t=\varpi(b-a)$, and the
third phase is
$\varpi\bigl(a+\omega(b-a)-\gamma v^2\bigr)
=\varpi\bigl(\overline\omega a+\omega b-\gamma v^2\bigr)$. If it
belonged to $S$, some $\ell\in\Z[\omega]$ would satisfy
$|\overline\omega a+\omega b-\gamma v^2-\ell|<1/6$, and therefore
\[
 |\gamma v^2+\ell|<\tfrac16+|a|+|b|<\tfrac12 .
\]
But $|\gamma v^2|=1/2$, so $|\gamma v^2+\ell|=1/2$ for $\ell=0$ and
$|\gamma v^2+\ell|\ge|\ell|-1/2\ge1/2$ for $\ell\ne0$. This is a
contradiction.

\textup{(iv)} By \textup{(ii)}, the average of $f$ over $N$ distinct
points has mean $d_\triangle$ and variance
$d_\triangle(1-d_\triangle)/N$. By the remark after
Proposition~\ref{prop:averages}, $g_z=d_\triangle$ for every $z$. Hence
$b_z=\one_{\{g_z>0\}}=1$, and the proxy \eqref{eq:proxy-law} is the law
of independent coins.

\textup{(v)} Let $q$ be measurable with $p_\triangle\st q$, and couple
the canonical processes as $F_z\le Q_z$ by Lemma~\ref{lem:coupling}.
Fix $z$ and, for each $N$, choose $N$ distinct points within distance
$1/N$ of $z$. By \textup{(ii)} the average of $F$ over these points
converges to $d_\triangle$ in $L^2$ as $N\to\infty$, and by
Theorem~\ref{thm:criterion}\textup{(iii)} the average of $Q$ over them
converges to $Q_z$ in $L^2$. The first average is at most the second,
so $Q_z\ge d_\triangle>0$ almost surely. As $Q_z$ is binary, $Q_z=1$
almost surely.
\end{proof}

Parts \textup{(iv)} and \textup{(v)} are proved directly and do not use
Theorem~\ref{thm:radial}: here the local averages converge because of
pairwise independence, and \textup{(v)} proves by hand the leastness
that Theorem~\ref{thm:envelope} gives for an arbitrary law.
The proposition shows that for unit triangles the step from a law to a
measurable law cannot be made by any construction that only adds
points: every measurable set containing the samples of $p_\triangle$,
in the sense of the stochastic order, is the whole plane. It also gives,
for every finite point set $P$, a random subset of $P$ that contains no
unit triangle, contains each point with probability $0.1007\ldots$, and
contains any two points independently.

\begin{remark}[An explicit measurable set behind $p_\triangle$]
\label{rem:triangle-set}
Consider the open set
\[
 A_\triangle=\bigl\{z\in\C:\ \dist\bigl(z^2/2,\ \Z[\omega]\bigr)<1/6\bigr\}
 =\{z:\ \varpi(z^2/2)\in S\}.
\]
The computation in the proof of
Proposition~\ref{prop:triangle-law}\textup{(iii)}, with $U=0$,
$\chi=0$ and $\gamma=1/2$, shows that $A_\triangle$ contains no unit
triangle. Its density is $\lambda(S)=d_\triangle$, and $p_\triangle$ is
the limit of its random placements: for every probe $X$, if $s$ is
uniform in the square $Q_L$ and $R$ is uniform in $\cK$, the
distribution of the pattern $\{x\in X:s+Rx\in A_\triangle\}$ converges
to $\pi_X^{p_\triangle}$ as $L\to\infty$. To see this for a rotation
$R=e^{i\phi}$, choose a basis $y_1,\ldots,y_n$ of the
$\Z[\omega]$-module generated by $X$, which is free because $\Z[\omega]$
is a principal ideal domain, and write $x=\sum_ic_{x,i}y_i$ with
$c_{x,i}\in\Z[\omega]$. Then
\[
 \varpi\bigl((s+e^{i\phi}x)^2/2\bigr)
 =\varpi(s^2/2)+\sum_ic_{x,i}\,\varpi(se^{i\phi}y_i)
  +\varpi\bigl(e^{2i\phi}x^2/2\bigr).
\]
By Weyl's criterion the point
$\bigl(\varpi(s^2/2),\varpi(se^{i\phi}y_1),\ldots,\varpi(se^{i\phi}y_n)\bigr)$
becomes uniformly distributed in $\Tw^{\,n+1}$ as $L\to\infty$: a
nontrivial character of $\Tw^{\,n+1}$ composed with this map is the
exponential of a real polynomial in $s$ of degree two whose quadratic
part is nonzero, or of a nonzero real linear form. For the linear form
this uses that $y_1,\ldots,y_n$ are linearly independent over
$\Z[\omega]$ and that the characters of $\Tw$ are the maps
$\varpi(z)\mapsto\exp(2\pi i\operatorname{Re}(\bar az))$ with $a$ in the
dual lattice $(2i/\sqrt3)\Z[\omega]$, which is a $\Z[\omega]$-module. In
the limit the three terms become $U$, $\chi(x)$ and
$\varpi(\gamma x^2)$ with $\gamma=e^{2i\phi}/2$: by the first paragraph
of the proof of Proposition~\ref{prop:triangle-law},
$(\chi(y_1),\ldots,\chi(y_n))$ is uniform in $\Tw^{\,n}$. The boundary
of $S$ is a null set, so the pattern distributions converge for each
fixed $\phi$, and bounded convergence handles the average over $\phi$.
Reflections are treated in the same way.

Cutting $A_\triangle\cap Q_L$ out and repeating it periodically with
corridors of width greater than one, as in
Lemma~\ref{lem:m-bounded}, gives periodic sets avoiding $\Ttri$ whose
laws converge to $p_\triangle$ on every finite probe. Thus
$p_\triangle$ belongs to the finite-probe closure of $\cM(\Ttri)$,
although its envelope does not vanish on $\Ttri$. The set $A_\triangle$
is related to Bourgain's example of a set of positive density that
omits three-term progressions with certain large gaps \cite{Bourgain}.
\end{remark}

\subsection{What remains open}

Proposition~\ref{prop:triangle-law} removes the method of
Section~\ref{sec:inheritance} for unit triangles, but it does not
separate the two densities. The law $p_\triangle$ has density
$0.1007\ldots$, far below $m(\Ttri)\ge1/2$, and by
Remark~\ref{rem:triangle-set} it is a limit of laws of periodic sets
avoiding unit triangles. We do not know whether
\[
 a(\Ttri)=m(\Ttri),
\]
that is, whether every finite point set contains a subset without unit
triangles of relative size at least $m(\Ttri)-o(1)$ only because
measurable sets of that density exist, or whether finite point sets
allow more. By Proposition~\ref{prop:triangle-general} both numbers lie
in $[1/2,\,9/16]$. An affirmative answer would follow if every law in
$\cP(\Ttri)$ were a finite-probe limit of laws of periodic sets
avoiding unit triangles. Proposition~\ref{prop:triangle-law} shows that
such an approximation cannot come from a measurable law lying above the
given one.

\section{Exact periodic realization}\label{sec:exact-periodic}

Periodic approximation does not imply exact realization by a single periodic
set. We first give an obstruction and then characterize exact realization.
All statements in this section are classical; no radial rigidity theorem is
used. They hold with or without a forbidden family.

\subsection{The law on measurable sets}

For a measurable law $p$, let $\nu_p$ denote its invariant
probability law on
\[
 \mathcal S=\{\one_B:B\subseteq\R^2\text{ is measurable}\}/\text{equality a.e.},
\]
equipped with the local $L^1$ topology. This is a Polish space, and the
action of $\cG=\R^2\rtimes \cK$ is continuous. The measure $\nu_p$ is distinct
from the canonical Radon coordinate law $\mu_p$ of Section~\ref{sec:abstract}:
the former records measurable sets modulo null sets, whereas the latter
is a measure on the compact space of pointwise configurations.

The measure $\nu_p$ is intrinsic to $p$. Indeed, for bounded rational
rectangles $Q_1,\ldots,Q_m$, Fubini gives
\[
 \E\prod_{j=1}^m\int_{Q_j}\one_B(x)\,dx
 =\int_{Q_1\times\cdots\times Q_m}
       p(\{x_1,\ldots,x_m\})\,dx_1\cdots dx_m.
\]
The bounded rectangle integrals have moment-determinate joint
distributions. Their countable collection determines the local $L^1$
class and its Borel structure, so these identities determine $\nu_p$.
Conversely, stochastic continuity in Theorem~\ref{thm:criterion} gives
\begin{equation}\label{eq:recover-from-local-law}
 p(X)=\lim_{r\downarrow0}\int_{\mathcal S}
       \prod_{x\in X}
       \left(\frac1{|D_r|}\int_{x+D_r}\one_S(y)\,dy\right)\,d\nu_p(S),
\end{equation}
where $D_r$ is the disk of radius $r$. Each local average converges to the
corresponding membership variable in $L^1$ of the probability space.
Thus $\nu_p$ also determines all finite-point probabilities.

\subsection{A mixture obstruction}

\begin{example}[A measurable law with no exact periodic realization; \CL]
\label{ex:periodic-mixture}
Let $A_0$ be a periodic measurable set of positive density $a$.
Choose a uniformly placed copy of $A_0$ with probability $1/2$, and the
empty set otherwise. The resulting measurable law satisfies
\[
 p(X)=\tfrac12p_{A_0}(X)\quad(X\ne\varnothing),
 \qquad p(\{0\})=\tfrac12a.
\]
It vanishes on every forbidden family that $A_0$ avoids. It is not
$p_A$ for any single periodic measurable set $A$.

To see this, every periodic measurable set $A$ of density $b$ satisfies
\begin{equation}\label{eq:periodic-pairmean}
 \lim_{R\to\infty}\frac1{|D_R|}
     \int_{D_R}p_A(\{0,x\})\,dx=b^2.
\end{equation}
The average of $\one_A$ over a translated expanding disk tends to $b$
uniformly in its center, by periodicity. Apply this fact inside the
random-placement formula for $p_A$ and use the invariance of $D_R$ under
$\cK$ to obtain~\eqref{eq:periodic-pairmean}. For the mixture above, the
left-hand side is $a^2/2$, whereas the square of its singleton probability
is $a^2/4$.
\end{example}

\subsection{A dynamical characterization}

We call a class $S\in\mathcal S$ periodic if there are linearly independent
vectors $v_1,v_2$ such that $S+v_i=S$ modulo null sets. Equivalently, its
translation stabilizer contains a full-rank lattice.
This is a Borel condition: bound $|v_i|$ by $n$ and
$|\det(v_1,v_2)|$ below by $1/n$, project the closed period relation
over this compact parameter set, and take the union over $n\ge1$.

\begin{proposition}[Exact periodic realization; \CL]
\label{prop:exact-periodic}
Let $p$ be a measurable law. There exists a deterministic
periodic measurable set $A$ with $p=p_A$ if and only if
\begin{enumerate}
\item $\nu_p$ is ergodic under $\cG=\R^2\rtimes \cK$;
\item $\nu_p$-almost every class is periodic modulo null sets.
\end{enumerate}
Here $\cK$ is the same rotation or orthogonal group as in the definition of
$p_A$. If moreover $p$ vanishes on a forbidden family $\cT$, the set $A$
can be chosen to avoid $\cTbar$.
\end{proposition}

\begin{proof}
The orbit of a periodic class is compact. If $\Lambda$ is a period lattice,
the orbit map can be parametrized by the compact space
$(\R^2/\Lambda)\times \cK$: first translate the set in its original
coordinates, and then apply an element of $\cK$. Its image in $\mathcal S$
is the full $\cG$-orbit.

The uniform random-placement law is the unique invariant probability on
this orbit. One may use uniqueness of invariant measure on a homogeneous
space, normalized to have mass one. Alternatively, average a bounded
continuous observable over translations in expanding squares and over
$\cK$. For every initial member of the periodic orbit, these averages
converge to the same random-placement integral, by averaging continuous
periodic functions over expanding squares. Integrating against any
invariant probability and using bounded convergence proves uniqueness.
This invariant probability is ergodic, which establishes necessity.

For sufficiency, fix a countable base $(U_j)$ of $\mathcal S$ and a
countable dense subgroup $\cG_0$ of $\cG$. For each $j$, the event
\[
 E_j=\{S:\overline{\cG S}\cap U_j\ne\varnothing\}
     =\bigcup_{h\in \cG_0}h^{-1}U_j
\]
is Borel and $\cG$-invariant. Ergodicity gives $\nu_p(E_j)\in\{0,1\}$.
After intersecting countably many full-measure events, all remaining
classes have orbit closures meeting exactly the same basic open sets.
Their orbit closures therefore coincide with a single closed set $C$.

Choose a periodic class $S_0$ from this full-measure family. Its orbit is
compact and hence closed, so $C=\cG S_0$. Every class in the family belongs
to $C$, and consequently $\nu_p$ is supported on this single periodic
orbit. By the uniqueness just proved, it is the random-placement
probability on that orbit.

Let $A$ be the set of density points of $S_0$. Translation invariance
of a class modulo null sets implies pointwise invariance of its set of
density points, so $A$ is periodic under the same lattice. The
fixed-point argument of Proposition~\ref{prop:avoidance}\textup{(i)},
or equivalently \eqref{eq:recover-from-local-law}, shows that equality
of the local $L^1$ laws gives $p=p_A$ on every finite real
configuration. Suppose finally that $p$ vanishes on $\cT$. The set $A$
differs from $S_0$ by a null set, so $A$ is its own set of density
points, and the same holds for every placed copy of $A$.
Proposition~\ref{prop:avoidance}\textup{(ii)}, applied to the random
placement of $A$, shows that almost every placed copy of $A$ avoids
$\cTbar$. Since $\cTbar$ is invariant under $\cG$, the set $A$ itself
avoids $\cTbar$.
\end{proof}

\begin{remark}[Translation-only laws]
If placements use translations only, exact periodic realization is
equivalent to measurable realizability, translation ergodicity, and the
existence of linearly independent $v_1,v_2$ satisfying
\[
 p(\{0,v_1\})=p(\{0,v_2\})=p(\{0\}).
\]
Indeed, each equality gives zero expected disagreement between the
membership indicators at $x$ and $x+v_i$. Fubini over a countable
exhaustion by bounded squares makes $v_i$ a period modulo null sets
almost surely. The preceding proposition then applies to the
translation action. Conversely, two lattice generators have these
equalities for a translation-placement law of a periodic set.
For laws averaging over rotations, different samples can have
differently oriented lattices, so common period vectors are not the
appropriate condition.
\end{remark}

\section{Scope, limitations, and further questions}\label{sec:scope}

\subsection{Other dimensions}
\label{sec:other-dims}

The radial theorem \cite[Theorem~6.1]{HNfinite} holds in $\R^n$ for
every $n\ge2$. Consider laws on the finite subsets of $\R^n$ that are
invariant under $\R^n\rtimes\mathrm{SO}(n)$ or $\R^n\rtimes\mathrm O(n)$,
and forbidden families invariant under the same group. The following
parts of the paper hold for them with the same proofs. The
continuous-factor, averaging, support and coupling arguments are
unchanged, the density-point argument is unchanged, the grid
construction uses cubes of diameter less than the prescribed
separation, the periodic mosaic uses cubes separated by corridors, and
the Bessel function $J_0$ is replaced by the corresponding radial
function of $\R^n$, which also tends to zero at infinity.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item Sections~\ref{sec:abstract}, \ref{sec:envelope} and
\ref{sec:pair-statistics}: the criterion, density points and avoidance,
periodic approximation for bounded families, the envelope with its
leastness and the bound $|X|(s-d)$, the proxy, and
Proposition~\ref{prop:spectral}.
\item Theorem~\ref{thm:inheritance} and
Proposition~\ref{prop:inherited-families}\textup{(i)}--\textup{(iii)}:
every family of pairs in $\R^n$ is inherited.
\item Theorem~\ref{thm:optimal-stability}, with $\alpha_0(\cT)$ removed
from the chain of equalities in its part \textup{(i)}, and
Theorem~\ref{thm:increasing-objectives}: for an inherited family,
$a(\cT)=m(\cT)$, every optimal law is measurable, and the stability
bounds hold.
\item The equality $a(\cT)=\inf_P\agf(P;\cT)$ for every family, by the
compactness argument after Theorem~\ref{thm:finite-programs}. Hence for
an inherited family in $\R^n$ the GFCN bounds converge to $m(\cT)$.
For distance sets this also follows from \cite[Theorem~1.1]{HNfinite}.
\end{itemize}

What does not extend is Lemma~\ref{lem:symmetrization}. Its proof uses
that the motion group of the plane is amenable as a discrete group, and
for $n\ge3$ the group $\mathrm{SO}(n)$ contains free subgroups. The
statements proved with that lemma are therefore proved here only in the
plane: the equality $a(\cT)=\alpha_0(\cT)$ of
Theorem~\ref{thm:finite-programs}, the covering bound of
Corollary~\ref{cor:covering}, and the implication
\textup{(i)}$\Rightarrow$\textup{(ii)} of
Proposition~\ref{prop:pair-data-laws}. The same applies to what is
deduced from them: the equalities with $\alpha_0$ in
Theorem~\ref{thm:optimal-stability}\textup{(i)},
Corollary~\ref{cor:distance-sets}\textup{(ii)} and
Proposition~\ref{prop:triangle-general}\textup{(i)}, the second
assertion of Corollary~\ref{cor:fractional}, and the implication from
\textup{(i)} to \textup{(ii)} and \textup{(iii)} in
Theorem~\ref{thm:pair-data}. For distance sets in $\R^n$ the
equality of $\alpha_0$ with the measurable density is part of
\cite[Theorem~1.1]{HNfinite}, which uses additional arguments. For an
unbounded family the corridor construction gives no periodic
approximation claim in any dimension.

\subsection{What the regular-cover transfer does and does not provide}

There are two transfer statements to distinguish in the December 2026
papers. The full-real radial decomposition in
\cite[Theorem~6.1]{HNfinite} is the input that yields our envelope for a
\emph{prescribed} law. The regular-cover theorem in the
Hadwiger--Nelson paper \cite[Theorem~5.3]{HNseven} says that the existence
of a proper $k$-colouring of the plane, with no two points at distance
one of the same colour, is equivalent to the existence of a closed
cover $(H_1,\ldots,H_k)$ with
\[
 H_i=\overline{\operatorname{int}H_i},\qquad
 \operatorname{int}H_i\cap\operatorname{int}H_j=\varnothing\ (i\ne j),
\]
whose individual interiors are $1$-avoiding. It also supplies a stationary
law on such covers. The theorem is an existence result about colourings,
and does not assert preservation of the input law's colour frequencies,
pair statistics, or higher-order probabilities.

Consequently, applying that theorem does not show that an arbitrary
law vanishing on unit pairs has an exact realization with a regular
boundary. An occupied/vacant encoding is not a proper two-colouring: the
vacant class is allowed to contain unit pairs. If vacancy is instead
made a free state, the law-preservation problem remains. In particular,
minimizing a cost attached only to the occupied support permits the
empty occupied set, and fixing the density or the entire input law
adds constraints that the stated regular-cover theorem does not address.
No regular-boundary conclusion is claimed here.

\subsection{Questions}

The results separate several natural questions that should not be
conflated.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*,itemsep=4pt]
\item \textbf{Finite configurations and measurable density.} For which
forbidden families is $a(\cT)=m(\cT)$? This is the question of
\cite[Section~7]{CDMVZ}, by Theorem~\ref{thm:finite-programs}. It holds
for inherited families, in particular for all families of pairs. Is
$a(\Ttri)=m(\Ttri)$? Is there an inherited family $\cT$ with a member
$T$ of at least three points and a law $p\in\cP(\cT)$ such that
$p(T')>0$ for every proper subset $T'$ of $T$? The last condition
excludes families in which the zeros on $T$ are forced by zeros on
smaller configurations.
\item \textbf{Full periodic approximation.} Let $\cT$ be bounded. Does
every law in $\cP(\cT)$ belong to the finite-probe closure of the laws
$p_A$ of deterministic periodic measurable sets avoiding $\cT$? An
affirmative answer gives $a(\cT)=m(\cT)$. We prove the approximation
for all measurable laws, for all optimal laws of an inherited family,
and for every conditional-independent proxy of a law that inherits
$\cT$. The pair-preserving construction does not settle it for the
original higher-order law, even for the empty family. Two remarks may
help to locate the difficulty. First, for a law that inherits $\cT$ the
forbidden family is not the obstacle: every measurable subset of the
envelope avoids $\cT$, so it would suffice to approximate the pair of
fields $(f,b)$ of Section~\ref{sec:envelope} on finite probes by pairs
$(f',b)$ with $f'$ jointly measurable and $f'\le b$. This is a question
about invariant binary processes on the discrete plane relative to
their continuous factor. Second, the law $p_\triangle$ of
Section~\ref{sec:triangles} is a finite-probe limit of laws of periodic
sets avoiding unit triangles, although no measurable law vanishing on
unit triangles lies above it. So for a family that is not inherited, an
approximation, if it exists, cannot in general be obtained by first
passing to a measurable law above the given one.
\item \textbf{Higher-order dependence.} Can one preserve specified
three-point or larger pattern distributions while transferring an
arbitrary law to measurable sets? The progression example shows that
independent resampling of the continuous projection loses information.
It does not show that another transfer must lose it.
\item \textbf{Finite extension.} Which solutions of a single finite
linear program of Section~\ref{sec:every-family} extend to a law?
Completeness of an extremal hierarchy does
not characterize extension of each of its feasible points.
\item \textbf{Exact periodic attainment.} When does an extremal law
satisfy the ergodicity and periodic-support criterion of
Proposition~\ref{prop:exact-periodic}? Periodic approximation proves
equality of suprema, but it does not prove that the maximal density is
attained by one periodic set.
\item \textbf{Geometric regularity with prescribed data.} Under what
extra hypotheses can one realize a law, or a chosen finite list of its
statistics, by sets with regular boundaries? The present envelope
controls measurability and probability laws, rather than boundary
geometry.
\end{enumerate}

\appendix
\section{Monotone couplings on an arbitrary coordinate set}
\label{app:coupling}

The following standard compactness argument records why stochastic order
on finite probes gives an actual monotone coupling of the canonical
Radon laws, even when the coordinate set is uncountable.

\begin{lemma}[Monotone coupling; \CL]\label{lem:coupling}
Let $I$ be any set and let $\mu,\nu$ be Radon probabilities on
$\Omega=\{0,1\}^{I}$. Suppose that every increasing function of finitely
many coordinates has expectation under $\mu$ at most its expectation
under $\nu$. Then there is a Radon probability $\lambda$ on
$\Omega\times\Omega$ with marginals $\mu,\nu$ such that
\[
 \lambda\{(\omega,\eta):\omega(i)\le\eta(i)\text{ for every }i\in I\}=1.
\]
The converse is immediate.
\end{lemma}

\begin{proof}
First fix a finite $J\subseteq I$. Form a bipartite graph with two copies
of $\{0,1\}^{J}$, joining a left state $a$ to a right state $b$ exactly
when $a\le b$ coordinatewise. Assign the left and right vertex masses
$\mu_J(a)$ and $\nu_J(b)$, the corresponding finite marginal
probabilities. The weighted Hall condition follows from stochastic
order: for every collection $L$ of left states, its neighbor set is the
upward closure $\mathord\uparrow L$, and
\[
 \mu_J(L)\le\mu_J(\mathord\uparrow L)
             \le\nu_J(\mathord\uparrow L).
\]
The finite max-flow/min-cut theorem therefore supplies a coupling
$\gamma_J(a,b)$ supported on pairs with $a\le b$.

This finite coupling extends to the prescribed full marginals. Write
$[a]_J=\{\omega:\omega|_J=a\}$ and, whenever its mass is positive, let
$\mu_a=\mu|_{[a]_J}/\mu([a]_J)$; define $\nu_b$ similarly. Then
\[
 \lambda_J=\sum_{a,b}\gamma_J(a,b)\,\mu_a\otimes\nu_b
\]
is a Radon probability (using Radon products) with marginals
$\mu,\nu$, and it is ordered on all coordinates of $J$. Terms of zero
weight are omitted, so no normalization of a zero-mass cylinder is
needed.

The set $\Gamma(\mu,\nu)$ of Radon couplings with these marginals is
nonempty and weak-* compact, viewed as a subset of the dual of
$C(\Omega\times\Omega)$. For each $i\in I$, the condition
\[
 \int\omega(i)(1-\eta(i))\,d\lambda(\omega,\eta)=0
\]
defines a closed subset of $\Gamma(\mu,\nu)$. The couplings
$\lambda_J$ establish the finite intersection property, so compactness
gives a coupling satisfying every one of these conditions.

It remains to justify the simultaneous statement for all $i$, rather
than intersecting uncountably many probability-one events. The complement
of the coordinatewise-order relation is the open set
\[
 U=\bigcup_{i\in I}\{(\omega,\eta):\omega(i)=1,\ \eta(i)=0\}.
\]
Every compact subset of $U$ is covered by finitely many of the displayed
zero-measure cylinders, and hence has measure zero. Radon inner
regularity on the open set $U$ gives $\lambda(U)=0$, as required.
\end{proof}

\section*{AI assistance and methodology}

The first version of this manuscript treated pairs at distance one
only. It was developed in collaboration with ChatGPT. The model
assisted with formulating the realizability questions, developing and
checking arguments, comparing the cited transfer results, and preparing
the exposition and \LaTeX\ source. Additional model passes checked the
measurable-version, stochastic-order, and periodic-realization arguments.
The mathematical dependencies are stated explicitly: all claims marked
\HN\ use the quoted radial decomposition of \cite{HNfinite}; the
remaining arguments are included in the paper. These checks are not a
formal verification of the proofs.

That draft was then refereed by Claude (Anthropic). The referee pass
read every proof, compared each citation with the cited source
(theorem numbers and statements in \cite{HNfinite,HNseven}, and the
existence and bibliographic data of the other preprints), and added
the references \cite{GalanFD,Crum,Doob}. It also contributed, for
distance one, the statements that now appear as
Remark~\ref{rem:any-field}, Corollaries~\ref{cor:covering} and
\ref{cor:fractional}, Propositions~\ref{prop:sharp-k} and
\ref{prop:sharp-k-constrained}, Remark~\ref{rem:gfcn-known},
Theorem~\ref{thm:pair-data} and
Proposition~\ref{prop:spectral}\textup{(ii)}.

The present version follows a question of the author: whether the
theorems can be stated for general forbidden configurations, such as
distance sets and unit triangles. Claude reorganized the paper
accordingly, separating the statements about arbitrary laws from those
that involve a forbidden family, and contributed the following
statements and their proofs:
Proposition~\ref{prop:avoidance}, Lemma~\ref{lem:m-bounded},
Proposition~\ref{prop:spectral}\textup{(i)},
Lemma~\ref{lem:symmetrization}, Theorem~\ref{thm:finite-programs} and
Proposition~\ref{prop:pair-data-laws} for general families,
Theorem~\ref{thm:inheritance},
Proposition~\ref{prop:inherited-families}, Remark~\ref{rem:threshold},
Corollary~\ref{cor:distance-sets}\textup{(iii)}--\textup{(iv)}, and
Section~\ref{sec:triangles}. The example of
Proposition~\ref{prop:triangle-law} and the set of
Remark~\ref{rem:triangle-set} were also tested numerically on two
million random unit triangles each: no triangle had all three vertices
occupied, and the observed single-point and two-point frequencies were
$0.101$ and $0.0102$ for the phases of the law, $0.101$ and $0.0101$
for the set. The convergence asserted in Remark~\ref{rem:triangle-set}
was tested in the same way on three further three-point probes; the
pattern frequencies of the set and of the law differed by less than
$0.001$.
The papers \cite{ACMVZ,CDMVZ} were consulted for the statements cited
from them; the statements cited from \cite{DV,MRVZ} were taken from
their abstracts.
The theorems of \cite{HNfinite,HNold} on which the paper depends were
not rechecked.


\begin{thebibliography}{99}
\raggedright
\urlstyle{same}

\bibitem{HNfinite}
OpenAI,
\emph{Finite tests for Euclidean distance colorings},
preprint, December 9, 2026.
\url{https://github.com/openai/math/blob/main/preprints/Finite-tests-for-Euclidean-distance-colorings-December-9-2026/paper.pdf}.

\bibitem{HNold}
OpenAI,
\emph{The Euclidean plane is not five-colorable},
preprint, September 23, 2026.
\url{https://github.com/openai/math/blob/main/preprints/The-Euclidean-plane-is-not-five-colorable-September-23-2026/paper.pdf}.

\bibitem{HNseven}
OpenAI,
\emph{The chromatic number of the Euclidean plane is seven},
preprint, December 9, 2026.
\url{https://github.com/openai/math/blob/main/preprints/The-chromatic-number-of-the-Euclidean-plane-is-seven-December-9-2026/paper.pdf}.

\bibitem{ACMVZ}
G. Ambrus, A. Csisz\'arik, M. Matolcsi, D. Varga and P. Zs\'amboki,
\emph{The density of planar sets avoiding unit distances},
Math. Program. \textbf{207} (2024), 303--327.

\bibitem{AM}
G. Ambrus and M. Matolcsi,
\emph{Density estimates of $1$-avoiding sets via higher order correlations},
Discrete Comput. Geom. \textbf{67} (2022), 1245--1256.

\bibitem{BHV}
B. Bekka, P. de la Harpe and A. Valette,
\emph{Kazhdan's Property (T)},
New Mathematical Monographs 11, Cambridge University Press, 2008.

\bibitem{Bourgain}
J. Bourgain,
\emph{A Szemer\'edi type theorem for sets of positive density in $\mathbb R^k$},
Israel J. Math. \textbf{54} (1986), 307--316.

\bibitem{Bukh}
B. Bukh,
\emph{Measurable sets with excluded distances},
Geom. Funct. Anal. \textbf{18} (2008), 668--697.

\bibitem{Crum}
M. M. Crum,
\emph{On positive-definite functions},
Proc. London Math. Soc. (3) \textbf{6} (1956), 548--560.

\bibitem{CDMVZ}
D. Czifra, \'A. D\'ucz, P. Madarasi, D. Varga and P. Zs\'amboki,
\emph{New bounds on simplex-avoiding sets in two dimensions},
preprint, arXiv:2611.23097, 2026.
\url{https://arxiv.org/abs/2611.23097}.

\bibitem{Doob}
J. L. Doob,
\emph{Stochastic Processes},
Wiley, New York, 1953.

\bibitem{Ducz}
\'A. D\'ucz,
\emph{Measurable independence density equals the finite independence-ratio infimum in the Euclidean plane},
Hexagon preprint 2610.00171v1, October 9, 2026.
\url{https://hexagonmath.org/2610.00171v1}.

\bibitem{DV}
\'A. D\'ucz and D. Varga,
\emph{A unit-distance graph in the plane with independence ratio below $1/4$},
preprint, arXiv:2606.28157, 2026.
\url{https://arxiv.org/abs/2606.28157}.

\bibitem{FM}
K. J. Falconer and J. M. Marstrand,
\emph{Plane sets with positive density at infinity contain all large distances},
Bull. London Math. Soc. \textbf{18} (1986), 471--474.

\bibitem{FKW}
H. Furstenberg, Y. Katznelson and B. Weiss,
\emph{Ergodic theory and configurations in sets of positive density},
in: Mathematics of Ramsey Theory, Springer, Berlin, 1990, 184--198.

\bibitem{GalanFD}
S. Gal\'an,
\emph{Measurable density bounds hold for all colourings of the plane with algebraic forbidden distances},
preprint, version 8, October 11, 2026.
\url{https://github.com/decalion89/chromatic-number-of-the-plane/blob/cb660f322dce47a773f347d39818ffc46e6ca72c/papers/forbidden-distances/forbidden-distances.pdf}.

\bibitem{GLR}
B. Galerne and R. Lachi\`eze-Rey,
\emph{Random measurable sets and covariogram realizability problems},
Adv. in Appl. Probab. \textbf{47} (2015), 611--639.

\bibitem{JK}
P. Jaming and M. N. Kolountzakis,
\emph{Reconstruction of functions from their triple correlations},
New York J. Math. \textbf{9} (2003), 149--164.

\bibitem{KK}
T. Keleti and M. N. Kolountzakis,
\emph{On the determination of sets by their triple correlation in finite cyclic groups},
Online J. Anal. Comb. \textbf{1} (2006), 18~pp.; arXiv:math/0603415.

\bibitem{KMOR}
T. Keleti, M. Matolcsi, F. M. de Oliveira Filho and I. Z. Ruzsa,
\emph{Better bounds for planar sets avoiding unit distances},
Discrete Comput. Geom. \textbf{55} (2016), 642--661.

\bibitem{LRM}
R. Lachi\`eze-Rey and I. Molchanov,
\emph{Regularity conditions in the realisability problem with applications to point processes and random closed sets},
Ann. Appl. Probab. \textbf{25} (2015), 116--149.

\bibitem{LiSu}
S. Li and Y. Su,
\emph{Every $n$ points in the plane contain $(m_1+o(1))n$ points with no unit distance},
preprint, arXiv:2610.15424, 2026.
\url{https://arxiv.org/abs/2610.15424}.

\bibitem{MRVZ}
M. Matolcsi, I. Z. Ruzsa, D. Varga and P. Zs\'amboki,
\emph{Constructing unit-distance graphs of low independence ratio using geometric fractional colourings},
preprint, arXiv:2311.10069v5, 2023, revised December 28, 2026.
\url{https://arxiv.org/abs/2311.10069v5}.

\bibitem{McMillan}
B. McMillan,
\emph{History of a problem},
J. Soc. Indust. Appl. Math. \textbf{3} (1955), 119--128.

\bibitem{Padberg}
M. Padberg,
\emph{The Boolean quadric polytope: some characteristics, facets and relatives},
Math. Programming \textbf{45} (1989), 139--172.

\bibitem{PRS}
L. Pebody, A. J. Radcliffe and A. D. Scott,
\emph{Finite subsets of the plane are $18$-reconstructible},
SIAM J. Discrete Math. \textbf{16} (2003), 262--275.

\bibitem{RSreals}
A. J. Radcliffe and A. D. Scott,
\emph{Reconstructing subsets of reals},
Electron. J. Combin. \textbf{6} (1999), Research Paper~20.

\bibitem{Shepp}
L. A. Shepp,
\emph{Covariances of unit processes},
in: Proc. Working Conf. Stochastic Processes, Santa Barbara, California, 1967, 205--218.

\end{thebibliography}
\end{document}